\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage{microtype}
\DisableLigatures[f,-]{encoding = T1, family = tt*}

\usepackage[
  a4paper,
  top=27mm,
  bottom=29mm,
  left=25mm,
  right=25mm,
  headheight=16pt,
  headsep=7.5mm,
  footskip=11mm,
]{geometry}

\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{array,tabularx}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[
  font=footnotesize,
  labelfont=bf,
  labelsep=period,
  skip=7pt,
]{caption}
\usepackage{xurl}
\usepackage[
  unicode=true,
  bookmarks=true,
  bookmarksopen=true,
  bookmarksnumbered=true,
  colorlinks=true,
]{hyperref}

\definecolor{linknavy}{HTML}{142E54}
\definecolor{subgray}{HTML}{3C424A}
\definecolor{hubblue}{HTML}{006BA4}
\definecolor{hubbluefill}{HTML}{DCEBF5}
\definecolor{hubpurple}{HTML}{5B3A82}
\definecolor{hubpurplefill}{HTML}{EEE7F5}
\definecolor{huborange}{HTML}{D55E00}
\definecolor{huborangefill}{HTML}{FBECE2}
\definecolor{midgray}{HTML}{6E757C}

\newcommand{\papertitle}{Macroscopic Spin Reduction from Two Holes\\[0.14em]
  in the Repulsive Square-Lattice Hubbard Model}
\newcommand{\pdfpapertitle}{Macroscopic Spin Reduction from Two Holes in the Repulsive Square-Lattice Hubbard Model}
\newcommand{\paperauthor}{Kou Misaki}
\newcommand{\affiliation}{Sakana AI, Japan}
\newcommand{\draftdate}{December 27, 2026}

\hypersetup{
  linkcolor  = linknavy,
  citecolor  = linknavy,
  urlcolor   = linknavy,
  pdftitle   = {\pdfpapertitle},
  pdfsubject = {Uniform macroscopic total-spin reduction and high-spin sector gap for two holes in the repulsive square-lattice Hubbard model across 0 <= U/t <= infinity and all even L >= 4},
  pdfauthor  = {\paperauthor},
}

\fancypagestyle{paperfirst}{%
  \fancyhf{}%
  \fancyfoot[C]{\footnotesize\thepage}%
}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.25\linespacing\@plus0.35\linespacing}{0.55\linespacing}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{0.90\linespacing\@plus0.25\linespacing}{0.38\linespacing}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}%
  \z@{0.55\linespacing\@plus0.15\linespacing}{-0.65em}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\@secnumfont}{\bfseries}
\def\@seccntformat#1{\csname the#1\endcsname.\hspace{0.55em}}
\renewcommand{\tocsection}[3]{%
  \indentlabel{\@ifnotempty{#2}{\makebox[2.1em][l]{#2.}}}#3}

\def\l@section{\@tocline{1}{0.2pt}{0pt}{0pt}{\footnotesize\linespread{1.02}\selectfont}}
\def\@starttoc#1#2{\begingroup
  \setTrue{#1}%
  \par\addvspace{0.35\baselineskip}%
  \noindent{\normalfont\normalsize\bfseries #2}\par\nopagebreak\vspace{0.18\baselineskip}%
  \makeatletter
  \@input{\jobname.#1}%
  \if@filesw
    \@xp\newwrite\csname tf@#1\endcsname
    \immediate\@xp\openout\csname tf@#1\endcsname \jobname.#1\relax
  \fi
  \global\@nobreakfalse \endgroup
  \addvspace{0.35\baselineskip}%
  \let\tableofcontents\relax
}
\makeatother
\AddToHook{cmd/section/before}{\par\Needspace{8\baselineskip}}

\numberwithin{equation}{section}
\newtheoremstyle{hubthm}
  {8pt plus 2pt minus 1.5pt}
  {8pt plus 2pt minus 1.5pt}
  {\itshape}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\newtheoremstyle{hubrem}
  {6pt plus 2pt minus 1.5pt}
  {6pt plus 2pt minus 1.5pt}
  {\normalfont}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\theoremstyle{hubthm}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{hubrem}
\newtheorem{remark}[theorem]{Remark}

\AddToHook{env/theorem/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/proposition/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/lemma/before}{\par\Needspace{6\baselineskip}}

\renewenvironment{abstract}{%
  \par\vspace{0.44\baselineskip}%
  \begin{list}{}{%
    \setlength{\leftmargin}{8.5mm}%
    \setlength{\rightmargin}{8.5mm}%
    \setlength{\topsep}{0pt}%
    \setlength{\partopsep}{0pt}%
    \setlength{\parsep}{0pt}%
    \setlength{\itemsep}{0pt}%
    \setlength{\listparindent}{1.2em}%
  }%
  \item\relax
  \small\linespread{1.05}\selectfont
  \noindent{\bfseries Abstract.}\hspace{0.45em}\ignorespaces
}{%
  \end{list}%
  \par\vspace{0.34\baselineskip}%
}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Nat}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\1}{\mathbf 1}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\Smax}{S_{\max}}
\newcommand{\wL}{w_L}
\newcommand{\Xlu}{X_{L,u}}
\newcommand{\Dstar}{\Delta_*}
\newcommand{\cF}{\mathcal F}
\newcommand{\cH}{\mathcal H}
\newcommand{\cR}{\mathcal R}
\newcommand{\cC}{\mathcal C}
\newcommand{\cS}{\mathcal S}
\newcommand{\cW}{\mathcal W}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\begin{document}
\thispagestyle{paperfirst}
\pdfbookmark[1]{Title and abstract}{title}
\begin{center}
  {\bfseries\fontsize{13.8pt}{18.2pt}\selectfont\papertitle\par}
  \vspace{0.58\baselineskip}
  {\normalsize\scshape\paperauthor\par}
  \vspace{0.12\baselineskip}
  {\small\itshape\affiliation\par}
  \vspace{0.14\baselineskip}
  {\footnotesize\color{subgray}\draftdate\par}
\end{center}

\begin{abstract}
In the single-orbital Hubbard model with uniform nearest-neighbor hopping on an even periodic \(L \times L\) square torus, a single hole at infinite repulsion drives full Nagaoka ferromagnetism (\(S = \Smax\)), whereas adding a second hole destabilizes saturation while leaving open how much spin is lost when finite size and finite repulsion compete. Although the energy advantage of reducing the spin vanishes as \(O(L^{-2})\) at \(U = \infty\), finite repulsion \(U < \infty\) restores double occupancy and an extensive energy scale \(O(L^2/(1 + U/t))\), interpolating from weak-coupling covalent bonding to large-\(U\) antiferromagnetic superexchange; the two scales collide across the crossover \(1 + U/t \asymp L^4\), where finite-repulsion corrections become comparable to the projected energy advantage and doublon-changing hops threaten high-spin lower bounds. Here we prove unconditionally and nonperturbatively that two holes (\(N_e = L^2 - 2\)) force a macroscopic spin deficit \(\Smax - S > 10^{-120} L^2\) in every ground multiplet on every even torus \(L \ge 4\) and at every repulsion \(0 \le U/t \le \infty\), retaining all doubly occupied configurations at finite \(U\) and projecting directly at \(U = \infty\) without exchanging thermodynamic and strong-coupling limits. In hopping units (\(t = 1\), zero flux), writing \(\wL = 4\sin^2(\pi/L)\) and \(X = L^2/(1 + U/t)\) (with \(X = 0\) at \(U = \infty\)), the polarized minimum is \(E_F = -8 + \wL\), the ground-state energy obeys \(\Dstar \le E_F - E_0 \le \wL + 256 X\) with \(\Dstar = (\wL + X)/32768\), and the entire high-spin band \(\Smax - S \le 10^{-120} L^2\) (as well as every state with at most \(10^{-120} L^2\) down spins) lies at least \(\Dstar\) above \(E_0\). The proof combines a reciprocal-weight edge inequality that preserves the sharp projected Pauli coefficient at finite \(U\) up to a controlled additive loss with an explicit two-strip and vertical-dimer variational state capturing the \(O(X)\) energy gain, closed uniformly across all \((L, U/t)\) by a single fixed convex combination. All main theorems have been mechanically verified in Lean~4.36.0.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{Context and main problem}\label{subsec:context}

In the single-orbital repulsive Hubbard model~\cite{Hubbard1963}, itinerant kinetic energy and local Coulomb repulsion compete to govern ground-state magnetism near half filling. At half filling on any finite connected bipartite lattice with real hopping and \(0 < U < \infty\), Lieb's theorem establishes a unique ground multiplet of total spin \(S = \frac{1}{2}\abs{\abs{\Lambda_A} - \abs{\Lambda_B}}\), hence a unique spin singlet for equal sublattices~\cite{Lieb1989}. In the strong-coupling regime, virtual hopping generates antiferromagnetic superexchange~\cite{Anderson1959}, with leading nearest-neighbor coupling \(J = 4t^2/U\) at half filling~\cite{Takahashi1977}.

Removing a single electron at \(U = \infty\) reverses this tendency completely: as Nagaoka showed for the Hubbard model~\cite{Nagaoka1965,Nagaoka1966} (alongside Thouless's analysis of vacancy-induced exchange in solid \({}^3\mathrm{He}\)~\cite{Thouless1965}), kinetic energy alone drives full spin polarization. For nonnegative hopping in our sign convention, Tasaki's connectivity formulation~\cite{Tasaki1989,Tasaki1998} guarantees a unique ferromagnetic ground multiplet of spin \(\Smax = N_e/2\), and the graph criterion of Bobrow, Stubis, and Li~\cite{Bobrow2018} encompasses the periodic square tori studied here. Related Nagaoka correlations have been observed experimentally in a four-dot plaquette with three electrons~\cite{Dehollain2020} and around particle dopants in a triangular optical lattice~\cite{Lebrat2024}.

Adding a second hole destabilizes full polarization on the even square torus. At \(U = \infty\), spin-twist calculations by Dou\c{c}ot and Wen~\cite{Doucot1989} and a three-body analysis of two holes with one reversed spin by Fang, Ruckenstein, Dagotto, and Schmitt-Rink~\cite{Fang1989} pointed to instability of the saturated state; T\'oth~\cite{Toth1991} proved a one-spin-flip instability on a class of product graphs including sufficiently large square tori, and S\"ut\H{o}~\cite[Theorem~2(iv)]{Suto1991} proved that maximal spin never occurs in the ground state on even square tori with two holes at any repulsion \(0 \le U \le \infty\). Yet at \(U = \infty\) the total energy advantage \(E_F - E_0\) vanishes in the thermodynamic limit for any fixed hole count~\cite{Trugman1990}, while Tian analyzed two holes with open boundary conditions~\cite{Tian1991JPA} and thermodynamic stability for a range of subextensive hole numbers~\cite{Tian1991PRB}. Energy convergence alone leaves open whether the ground state loses a macroscopic fraction of its spin or differs from full polarization by only \(o(V)\) spin flips.

For the projected infinite-\(U\) model on the square torus, the companion Lean formalization~\cite{MisakiInfiniteU} resolved this question for sufficiently large sizes (\(L \ge 10^{50}\)) by combining a corrected spin-spiral trial state (\(E_0 + 8 \le (1 - 1/128)\wL\)) with a sharp finite-volume Pauli exclusion bound for dilute down-spin states (\(m \le 10^{-120} L^2\)), proving \(\Smax - S \ge 10^{-120} L^2\) in every ground multiplet despite \(E_F - E_0 = \Theta(L^{-2})\).

That infinite-\(U\) theorem left two fundamental questions unanswered. First, at finite \(U\) the fixed-charge Hilbert space retains all doubly occupied configurations, and away from half filling the strong-coupling expansion retains carrier motion alongside virtual-doublon exchange~\cite{Chao1977,MacDonald1988}. In hopping units, the resulting extensive exchange scale is of order \(L^2 t/U\) at large \(U/t\), which our uniform scale \(X = L^2/(1 + U/t)\) tracks smoothly down to \(U = 0\). Because an unconstrained finite-\(U\) state can lower its energy through double occupancy, any high-spin lower bound must control doublon-changing hops without degrading the sharp leading coefficient \(1\) of the projected Pauli penalty \(\wL = 4\sin^2(\pi/L)\) across the crossover \(1 + U/t \asymp L^4\) where \(\wL\) and \(X\) compete. Second, one would like an unconditional theorem covering every even torus \(L \ge 4\) rather than only asymptotically huge boxes \(L \ge 10^{50}\), with a quantitative energy separation holding uniformly in both \(L\) and \(U/t\).

\subsection{Main results}\label{subsec:main-results}

Consider spin-\(1/2\) electrons on the periodic square torus \(\Lambda_L = (\Z/L\Z)^2\) of side length \(L \ge 4\), with \(V = L^2\) sites, one orbital per site, zero magnetic flux, and \(N_e = V - 2\) electrons. Write \(\Smax = (L^2 - 2)/2\) for the maximum total spin. Working in units of the positive hopping amplitude \(t > 0\), let \(u = U/t \in [0,\infty]\) parameterize the on-site repulsion: at every finite \(u \in [0,\infty)\), the physical Hilbert space \(\cH_{L,u}\) is the full \(N_e = L^2 - 2\) electron sector of the \(2^{2L^2}\)-dimensional Fock space \(\cF_L\) retaining all double occupancies \(D = \sum_{x \in \Lambda_L} n_{x,\uparrow} n_{x,\downarrow}\), while at the projected endpoint \(u = \infty\), \(\cH_{L,\infty} = \ker(D) \cap \cH_{L,0}\) enforces \(D = 0\) directly in each finite box. The Hamiltonian with bare nearest-neighbor electron hopping \(+1\) is
\begin{equation}\label{eq:intro-H}
  H_{L,u} = C_u \Bigl( \sum_{a \in \{\pm e_1, \pm e_2\}} \sum_{x \in \Lambda_L} \sum_{\sigma \in \{\uparrow,\downarrow\}}
    c_{x,\sigma}^\dagger c_{x+a,\sigma} + u D \Bigr) C_u
  \qquad (0 \le u < \infty),
\end{equation}
and \(H_{L,\infty} = C_\infty T_L C_\infty\), where \(C_u\) is the orthogonal projection onto \(\cH_{L,u}\) and \(T_L\) denotes the hopping sum in~\eqref{eq:intro-H}. On every even torus \(L \ge 4\), an explicit staggered unitary involution commuting with the total-spin Casimir \(\mathbf{S}^2\) transforms \(H_{L,u}\) into the conventional negative-hopping Hamiltonian with \(-T_L\) (Proposition~\ref{prop:staggered}), so all spectral and spin-sector results are identical under both hopping signs.

For each \(L \ge 4\) and \(u \in [0,\infty]\), let \(E_0(L,u)\) denote the ground-state total energy of \(H_{L,u}\) on \(\cH_{L,u}\), let \(E(L,u; S)\) denote the infimum of \(\ip{f}{H_{L,u} f}\) over unit vectors \(f \in \cH_{L,u}\) satisfying \(\mathbf{S}^2 f = S(S+1) f\) (for real \(S \in \R\)), and let \(E_F(L,u) := E(L,u; \Smax)\) denote the minimum energy in the fully spin-polarized sector. Define the kinetic scale, the finite-repulsion scale, and the uniform sector-gap scale by
\begin{equation}\label{eq:intro-scales}
  \wL := 4\sin^2\!\Bigl(\frac{\pi}{L}\Bigr),
  \qquad
  \Xlu :=
  \begin{cases}
    \dfrac{L^2}{1 + u}, & 0 \le u < \infty,\\[8pt]
    0, & u = \infty,
  \end{cases}
  \qquad
  \Dstar(L,u) := \frac{\wL + \Xlu}{32768}.
\end{equation}
Write \(\delta := 10^{-120}\). Our principal result establishes uniform macroscopic spin reduction and quantitative high-spin separation across the entire two-parameter domain of even sizes \(L \ge 4\) and repulsions \(u \in [0,\infty]\).

\begin{theorem}[Uniform macroscopic spin reduction]\label{thm:main}
For every even integer \(L \ge 4\) and every repulsion \(u \in [0,\infty]\), the two-hole Hubbard Hamiltonian \(H_{L,u}\) satisfies all of the following simultaneously:
\begin{enumerate}
  \item \emph{Exact polarized energy.} \(E_F(L,u) = -8 + \wL\).
  \item \emph{Two-sided total-energy advantage.} The gap scale is strictly positive, \(\Dstar(L,u) > 0\), and
  \begin{equation}\label{eq:main-energy-window}
    \Dstar(L,u) \le E_F(L,u) - E_0(L,u) \le \wL + 256\,\Xlu.
  \end{equation}
  \item \emph{Uniform high-spin sector gap.} For every real \(S \in \R\) satisfying \(\Smax - S \le \delta L^2\),
  \begin{equation}\label{eq:main-sector-gap}
    E(L,u; S) - E_0(L,u) \ge \Dstar(L,u).
  \end{equation}
  \item \emph{Existence and macroscopic spin drop in every ground multiplet.} There exists a nonnegative spin \(S \ge 0\) with a nonempty spin sector in \(\cH_{L,u}\) achieving \(E(L,u; S) = E_0(L,u)\), and every real \(S\) satisfying \(E(L,u; S) = E_0(L,u)\) obeys the strict bound
  \begin{equation}\label{eq:main-spin-drop}
    \Smax - S > 10^{-120} L^2.
  \end{equation}
\end{enumerate}
\end{theorem}

The separation extends beyond sector minima to arbitrary states in the high-spin or low-down-spin subspaces, and therefore constrains every ground eigenstate regardless of accidental degeneracies between spin multiplets.

\begin{theorem}[Quadratic-form exclusion and ground eigenstates]\label{thm:exclusion}
Let \(L \ge 4\) be even and let \(u \in [0,\infty]\).
\begin{enumerate}
  \item For every vector \(f \in \cH_{L,u}\) of fixed down-spin number \(m \in \Nat\) with \(m \le \delta L^2\), and likewise for every vector \(f \in \cH_{L,u}\) of definite total spin \(S \in \R\) with \(\Smax - S \le \delta L^2\),
  \begin{equation}\label{eq:form-exclusion}
    \bigl(E_0(L,u) + \Dstar(L,u)\bigr)\norm{f}^2 \le \ip{f}{H_{L,u} f}.
  \end{equation}
  \item Every nonzero ground eigenstate \(f \in \cH_{L,u}\) (\(H_{L,u} f = E_0(L,u) f\)) satisfies \(\Smax - S > 10^{-120} L^2\) whenever \(\mathbf{S}^2 f = S(S+1) f\), and \(m > 10^{-120} L^2\) whenever \(f\) has fixed down-spin count \(m\).
\end{enumerate}
\end{theorem}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.98cm,y=0.98cm,>=Stealth,line cap=round,line join=round]
\begin{scope}
  \clip (1.10,0.95) rectangle (7.30,5.70);

  \fill[hubbluefill]
    (2.966,0.95) -- (2.966,1.466) -- (3.512,1.839) -- (3.899,2.115)
    -- (4.200,2.332) -- (5.133,3.013) -- (6.367,3.921) -- (7.300,4.609)
    -- (7.300,0.95) -- cycle;

  \fill[hubpurplefill]
    (2.966,1.466) -- (3.512,1.839) -- (3.899,2.115)
    -- (4.200,2.332) -- (5.133,3.013) -- (6.367,3.921) -- (7.300,4.609)
    -- (7.300,4.88) -- (2.966,4.88) -- cycle;

  \fill[white] (1.10,4.88) rectangle (7.30,5.08);
  \draw[midgray!65,densely dotted,line width=0.55pt] (1.10,4.88) -- (7.30,4.88);
  \draw[midgray!65,densely dotted,line width=0.55pt] (1.10,5.08) -- (7.30,5.08);

  \draw[hubblue,line width=1.0pt] (2.966,0.95) -- (2.966,4.88);

  \draw[hubpurple,densely dashed,line width=1.15pt]
    (2.966,1.466) -- (3.512,1.839) -- (3.899,2.115)
    -- (4.200,2.332) -- (5.133,3.013) -- (6.367,3.921) -- (7.300,4.609);

  \draw[huborange,line width=1.8pt] (2.966,5.22) -- (7.300,5.22);
  \fill[huborange] (2.966,5.22) circle (2.0pt);
  \foreach \px in {3.512,3.899,4.200} {
    \fill[huborange] (\px,5.22) circle (1.35pt);
  }

  \foreach \px in {2.966,3.512,3.899,4.200} {
    \fill[hubblue] (\px,0.95) circle (1.5pt);
  }

  \node[anchor=north west,font=\footnotesize\bfseries,inner sep=0pt] at (1.22,5.60) {(a)};

  \node[anchor=center,font=\fontsize{6.3pt}{7.5pt}\selectfont,text=subgray,align=center]
    at (2.03,3.05) {Uncovered\\(\(L < 4\))};

  \node[anchor=west,font=\fontsize{6.3pt}{7.6pt}\selectfont,text=hubpurple,align=left]
    at (3.12,4.22) {\textbf{Kinetic scale}\\\(\wL > X\)\\\(E_F{-}E_0 \asymp L^{-2}\)};

  \node[anchor=east,font=\fontsize{6.3pt}{7.6pt}\selectfont,text=hubblue,align=right]
    at (7.16,1.72) {\textbf{Finite-\(u\) scale}\\\(X > \wL\)\\\(E_F{-}E_0 \asymp L^2/(1+u)\)};

  \node[anchor=south west,font=\fontsize{6.1pt}{7.0pt}\selectfont,text=hubpurple,rotate=34]
    at (4.05,2.34) {\(X = \wL\;\;(1+u \asymp L^4)\)};

  \node[anchor=south east,font=\fontsize{6.0pt}{6.8pt}\selectfont\bfseries,text=huborange]
    at (7.20,5.24) {\(u=\infty\) (even \(L\ge 4\))};
\end{scope}

\draw[black,line width=0.7pt] (1.10,0.95) rectangle (7.30,5.70);
\foreach \lx/\lbl in {0/1, 0.602/4, 1.0/10, 2.0/10^2} {
  \pgfmathsetmacro{\xx}{1.10+3.10*\lx}
  \draw[black,line width=0.55pt] (\xx,0.95) -- (\xx,1.07);
  \draw[black,line width=0.55pt] (\xx,5.70) -- (\xx,5.58);
  \node[below=2pt,font=\scriptsize] at (\xx,0.95) {\(\lbl\)};
}
\foreach \lx in {0.301, 0.778, 0.903, 1.301, 1.699} {
  \pgfmathsetmacro{\xx}{1.10+3.10*\lx}
  \draw[black,line width=0.4pt] (\xx,0.95) -- (\xx,1.02);
  \draw[black,line width=0.4pt] (\xx,5.70) -- (\xx,5.63);
}
\node[font=\footnotesize] at (4.20,0.28) {Torus side length \(L\) (even \(L \ge 4\))};

\foreach \ly/\lbl in {0/10^0, 2/10^2, 4/10^4, 6/10^6} {
  \pgfmathsetmacro{\yy}{0.95+0.57143*\ly}
  \draw[black,line width=0.55pt] (1.10,\yy) -- (1.22,\yy);
  \draw[black,line width=0.55pt] (7.30,\yy) -- (7.18,\yy);
  \node[left=2pt,font=\scriptsize] at (1.10,\yy) {\(\lbl\)};
}
\foreach \ly in {1, 3, 5} {
  \pgfmathsetmacro{\yy}{0.95+0.57143*\ly}
  \draw[black,line width=0.4pt] (1.10,\yy) -- (1.17,\yy);
  \draw[black,line width=0.4pt] (7.30,\yy) -- (7.23,\yy);
}
\draw[black,line width=0.55pt] (1.10,5.22) -- (1.22,5.22);
\draw[black,line width=0.55pt] (7.30,5.22) -- (7.18,5.22);
\node[left=2pt,font=\scriptsize,text=huborange] at (1.10,5.22) {\(\infty\)};
\node[rotate=90,font=\footnotesize] at (0.28,3.32) {Repulsion scale \(1 + U/t\)};

\begin{scope}
  \clip (9.15,0.95) rectangle (15.75,5.70);

  \fill[hubbluefill]
    (9.150,2.2321) -- (9.150,3.591) -- (9.425,3.588) -- (9.700,3.583) -- (9.975,3.575)
    -- (10.250,3.560) -- (10.525,3.535) -- (10.800,3.495) -- (11.075,3.433) -- (11.350,3.345)
    -- (11.625,3.229) -- (11.900,3.091) -- (12.175,2.939) -- (12.450,2.785) -- (12.725,2.642)
    -- (13.000,2.520) -- (13.275,2.424) -- (13.550,2.355) -- (13.825,2.310) -- (14.100,2.281)
    -- (14.375,2.264) -- (14.650,2.254) -- (14.925,2.249) -- (15.200,2.245) -- (15.475,2.243)
    -- (15.750,2.242) -- (15.750,2.2321) -- cycle;

  \draw[huborange,line width=1.15pt] (9.15,2.2321) -- (15.75,2.2321);

  \draw[hubblue!80,densely dashed,line width=0.95pt]
    (9.150,4.048) -- (9.425,4.045) -- (9.700,4.040) -- (9.975,4.031) -- (10.250,4.016)
    -- (10.525,3.991) -- (10.800,3.949) -- (11.075,3.885) -- (11.350,3.792) -- (11.625,3.669)
    -- (11.900,3.517) -- (12.175,3.343) -- (12.450,3.153) -- (12.725,2.952) -- (13.000,2.745)
    -- (13.275,2.534) -- (13.550,2.321) -- (13.825,2.107) -- (14.100,1.892) -- (14.375,1.676)
    -- (14.650,1.461) -- (14.925,1.245) -- (15.200,1.029) -- (15.301,0.950);

  \draw[hubpurple,dash dot,line width=1.05pt]
    (13.489104421,0.950) -- (13.4892,2.177) -- (13.4897,2.869) -- (13.4916,3.382)
    -- (13.4970,3.806) -- (13.5102,4.169) -- (13.5305,4.415) -- (13.5733,4.665)
    -- (13.6566,4.892) -- (13.7745,5.050) -- (13.9267,5.159) -- (14.1485,5.242)
    -- (14.4060,5.292) -- (14.6500,5.317) -- (15.0877,5.338) -- (15.7500,5.349);

  \draw[hubblue,line width=1.35pt]
    (9.150,3.591) -- (9.425,3.588) -- (9.700,3.583) -- (9.975,3.575) -- (10.250,3.560)
    -- (10.525,3.535) -- (10.800,3.495) -- (11.075,3.433) -- (11.350,3.345) -- (11.625,3.229)
    -- (11.900,3.091) -- (12.175,2.939) -- (12.450,2.785) -- (12.725,2.642) -- (13.000,2.520)
    -- (13.275,2.424) -- (13.550,2.355) -- (13.825,2.310) -- (14.100,2.281) -- (14.375,2.264)
    -- (14.650,2.254) -- (14.925,2.249) -- (15.200,2.245) -- (15.475,2.243) -- (15.750,2.242);

  \draw[midgray!60,dotted,line width=0.6pt] (11.35,0.95) -- (11.35,5.70);

  \node[anchor=north west,font=\footnotesize\bfseries,inner sep=0pt] at (9.27,5.60) {(b)};

  \draw[hubblue,line width=1.35pt] (9.35,5.12) -- (9.80,5.12);
  \node[anchor=west,font=\fontsize{6.1pt}{7.0pt}\selectfont,inner sep=0pt] at (9.88,5.12) {Convex combination};

  \draw[hubblue!80,densely dashed,line width=0.95pt] (9.35,4.80) -- (9.80,4.80);
  \node[anchor=west,font=\fontsize{6.1pt}{7.0pt}\selectfont,inner sep=0pt] at (9.88,4.80) {Spiral trial alone};

  \draw[hubpurple,dash dot,line width=1.05pt] (9.35,4.48) -- (9.80,4.48);
  \node[anchor=west,font=\fontsize{6.1pt}{7.0pt}\selectfont,inner sep=0pt] at (9.88,4.48) {Dimer trial alone};

  \draw[huborange,line width=1.15pt] (9.35,4.16) -- (9.80,4.16);
  \node[anchor=west,font=\fontsize{6.1pt}{7.0pt}\selectfont,inner sep=0pt] at (9.88,4.16) {Uniform floor \(1/32768\)};

  \node[anchor=west,align=left,font=\fontsize{5.8pt}{6.7pt}\selectfont,text=huborange,inner sep=0pt]
    at (9.32,1.52) {\(\Dstar/(\wL{+}X)\)\\\(= 2^{-15}\)};
  \draw[huborange,->,line width=0.55pt] (9.95,1.88) -- (9.95,2.18);
  \node[anchor=north east,font=\fontsize{6.1pt}{7.0pt}\selectfont,text=hubpurple]
    at (15.63,4.96) {\(\to 1/8 - \eta\)};
  \node[anchor=south west,font=\fontsize{6.0pt}{6.8pt}\selectfont,text=subgray]
    at (11.42,1.08) {\(X = \wL\)};
\end{scope}

\draw[black,line width=0.7pt] (9.15,0.95) rectangle (15.75,5.70);
\foreach \lx/\lbl in {-2/10^{-2}, -1/10^{-1}, 0/10^0, 1/10^1, 2/10^2, 3/10^3, 4/10^4} {
  \pgfmathsetmacro{\xx}{9.15+1.10*(\lx+2)}
  \draw[black,line width=0.55pt] (\xx,0.95) -- (\xx,1.07);
  \draw[black,line width=0.55pt] (\xx,5.70) -- (\xx,5.58);
  \node[below=2pt,font=\scriptsize] at (\xx,0.95) {\(\lbl\)};
}
\foreach \lx in {-1.5,-0.5,0.5,1.5,2.5,3.5} {
  \pgfmathsetmacro{\xx}{9.15+1.10*(\lx+2)}
  \draw[black,line width=0.4pt] (\xx,0.95) -- (\xx,1.02);
  \draw[black,line width=0.4pt] (\xx,5.70) -- (\xx,5.63);
}
\node[font=\footnotesize] at (12.45,0.28) {Scale ratio \(\xi = X/\wL\)};

\foreach \ly/\lbl in {-6/10^{-6}, -5/10^{-5}, -4/10^{-4}, -3/10^{-3}, -2/10^{-2}, -1/10^{-1}} {
  \pgfmathsetmacro{\yy}{0.95+0.86364*(\ly+6.0)}
  \draw[black,line width=0.55pt] (9.15,\yy) -- (9.27,\yy);
  \draw[black,line width=0.55pt] (15.75,\yy) -- (15.63,\yy);
  \node[left=2pt,font=\scriptsize] at (9.15,\yy) {\(\lbl\)};
}
\foreach \ly in {-5.5,-4.5,-3.5,-2.5,-1.5} {
  \pgfmathsetmacro{\yy}{0.95+0.86364*(\ly+6.0)}
  \draw[black,line width=0.4pt] (9.15,\yy) -- (9.22,\yy);
  \draw[black,line width=0.4pt] (15.75,\yy) -- (15.68,\yy);
}
\node[rotate=90,font=\scriptsize] at (8.02,3.32) {Rescaled gap \((E(S) - E_0)/(\wL + X)\)};
\end{tikzpicture}
\caption{Uniform all-repulsion coverage and two-scale gap separation in Theorems~\ref{thm:main} and~\ref{thm:exclusion}. (a)~Certified domain in the \((L, 1 + U/t)\) plane covering every even torus \(L \ge 4\) and every \(0 \le U/t \le \infty\), including the projected endpoint \(u = \infty\) (top line); the dashed curve \(X = \wL\) (\(1 + U/t = L^2/\wL \asymp L^4\)) separates the kinetic-dominated regime (\(\wL > X\)) from the finite-\(u\) regime (\(X > \wL\), extensive at fixed \(u\)), while \(L < 4\) lies outside the theorem. (b)~Exact analytical lower bounds on the rescaled high-spin sector separation \((E(L,u;S) - E_0(L,u))/(\wL + X)\) for \(\Smax - S \le 10^{-120} L^2\) as a function of \(\xi = X/\wL\), with \(\eta := 512 \cdot 10^{-120}\). Neither variational bound suffices uniformly on its own: the spiral-descent margin \((1/256 - \eta\xi)/(1+\xi)\) drops below \(2^{-15}\) for \(\xi > 127/(1 + 32768\eta)\) (and turns negative for \(\xi > 1/(256\eta)\)), whereas the two-strip and vertical-dimer margin \(((1/8 - \eta)\xi - 2817/256)/(1+\xi)\) turns positive only for \(\xi > 2817/(32 - 256\eta) \approx 88.03125\) and approaches \(1/8 - \eta\). Their fixed \(3999/4000\) and \(1/4000\) convex combination \((591/512000 + (1/32000 - \eta)\xi)/(1+\xi)\) (solid blue curve) stays strictly above the uniform floor \(\Dstar/(\wL + X) = 1/32768 = 2^{-15}\) across all \(\xi \in [0,\infty)\).}
\label{fig:regimes}
\end{figure}

\subsection{Advance over prior results and proof outline}\label{subsec:outline}

Relative to the projected infinite-\(U\) theorem~\cite{MisakiInfiniteU} (which treated only \(U = \infty\) on tori \(L \ge 10^{50}\)) and relative to S\"ut\H{o}'s qualitative exclusion of maximal-spin ground states~\cite{Suto1991}, Theorems~\ref{thm:main} and~\ref{thm:exclusion} make three simultaneous advances:
\begin{enumerate}
  \item \emph{All repulsions without limit exchange.} Finite repulsions \(0 \le u < \infty\) are treated directly on the full \(2^{2L^2}\)-dimensional electronic Fock space with all doubly occupied states retained, while \(u = \infty\) is placed on the same Fock basis by direct finite-box projection \(C_\infty\). Every estimate holds at fixed \((L, u)\); along any sequence of even sizes \(L \to \infty\) with arbitrary repulsions \(u_L \in [0,\infty]\), the elementary inequality \(16 \le \wL L^2 \le 64\) yields \(E_F - E_0 \asymp L^{-2} + X_{L,u_L}\) and \(\liminf_{L\to\infty}(\Smax - S)/L^2 \ge 10^{-120}\).
  \item \emph{Every even torus down to \(L = 4\).} For \(4 \le L < 10^{50}\), the interval \(m \le 10^{-120} L^2 < 1\) contains only the integer \(m = 0\), where the exact polarized energy \(E_F = -8 + \wL\) supplies the sharp projected bound directly without invoking the asymptotic Pauli scale \(L \ge 10^{50}\).
  \item \emph{Quantitative high-spin separation.} Rather than merely excluding \(S = \Smax\), Theorem~\ref{thm:main} establishes an explicit positive gap \(\Dstar = (\wL + X)/32768\) separating the entire high-spin band \(\Smax - S \le 10^{-120} L^2\) from \(E_0\), tracking both the \(O(L^{-2})\) kinetic scale and the \(O(L^2/(1+u))\) finite-repulsion scale across the crossover \(1 + u \asymp L^4\).
\end{enumerate}

The paper is organized as follows. Section~\ref{sec:model} constructs the full electronic Fock space, verifies the canonical anticommutation relations, proves the staggered hopping-sign equivalence on even tori, and establishes \(SU(2)\) symmetry, spectral attainment, highest-weight reduction, and exact nonemptiness of all physical spin sectors via disjoint singlets. Section~\ref{sec:projected} builds the fermionic intertwining isometry onto the ordered two-hole subspace and transfers the exact polarized energy, the spiral descent bound, and the projected dilute Pauli bound for all \(L \ge 4\). Section~\ref{sec:lower} introduces the reciprocal-weight configuration-edge inequality that leaves the zero-doublon block intact and yields the uniform finite-\(u\) quadratic-form lower bounds without any Pauli estimate on doubly occupied states. Section~\ref{sec:trial} constructs the two-strip and vertical-dimer variational state and derives the finite-\(u\) energy bound \(E_0 + 8 \le 12\wL - X/8\). Section~\ref{sec:assembly} combines the two variational bounds with fixed weights \(3999/4000\) and \(1/4000\) to prove Theorems~\ref{thm:main} and~\ref{thm:exclusion}. Section~\ref{sec:discussion} discusses physical implications and open problems. All eleven formal comparison targets have been mechanically verified in Lean~4~\cite{Lean4} (version~4.36.0) using Mathlib~\cite{Mathlib}; Appendix~\ref{app:verification} documents the standalone formalization (publicly available at \url{https://github.com/takkyu2/nagaoka-finite-u-lean} and archived on Zenodo at \url{https://doi.org/10.5281/zenodo.25667861}), including the theorem-to-declaration concordance, module mapping, and dual-kernel verification results.

\section{Electronic Hubbard Model and Spin Symmetry}\label{sec:model}

\subsection{Complete electronic Fock space and anticommutation relations}\label{subsec:fock}

Fix an integer \(L \ge 4\) and write \(\Lambda_L = (\Z/L\Z)^2\) for the periodic square torus of \(V = L^2\) sites. Each site \(x = (x_1, x_2) \in \Lambda_L\) is assigned a canonical linear rank \(\rho(x) := \bar x_1 L + \bar x_2 \in \{0,\dots,L^2-1\}\), where \(\bar x_j \in \{0,\dots,L-1\}\) is the standard residue representative of \(x_j \in \Z/L\Z\). The \(2L^2\) spin-orbital modes \((x,s) \in \Lambda_L \times \{\downarrow,\uparrow\}\) are linearly ordered by
\begin{equation}\label{eq:mode-index}
  \iota(x,\downarrow) := 2\rho(x),
  \qquad
  \iota(x,\uparrow) := 2\rho(x) + 1,
\end{equation}
so that down-spin precedes up-spin at every site. Because \(\rho\) is injective, \(\iota\) is a bijection onto \(\{0,\dots,2L^2-1\}\).

We construct the \(2^{2L^2}\)-dimensional electronic Fock space \(\cF_L = \C^{\cC_L}\), where \(\cC_L\) is the power set of \(\Lambda_L \times \{\downarrow,\uparrow\}\), around the fully up-polarized reference configuration \(|\Omega_\uparrow\rangle\) having one spin-up electron and zero spin-down electrons at every site. A subset \(c \in \cC_L\) specifies the reference-vacuum excitations: writing
\begin{equation}\label{eq:AB-sets}
  A(c) := \{x \in \Lambda_L : (x,\uparrow) \in c\},
  \qquad
  B(c) := \{x \in \Lambda_L : (x,\downarrow) \in c\},
\end{equation}
a bit in \(A(c)\) removes an up electron from \(|\Omega_\uparrow\rangle\), whereas a bit in \(B(c)\) adds a down electron. At each site \(x \in \Lambda_L\), the four local occupation states correspond to \((1_{A(c)}(x), 1_{B(c)}(x)) = (0,0)\) (singly occupied \(\uparrow\)), \((1,0)\) (empty), \((0,1)\) (doubly occupied \(\uparrow\downarrow\)), and \((1,1)\) (singly occupied \(\downarrow\)). In particular, the number of doubly occupied sites is
\begin{equation}\label{eq:doublon-count}
  D(c) := \abs{B(c) \setminus A(c)}.
\end{equation}

For any mode \(i = (x,\sigma)\) and configuration \(c \in \cC_L\), let \(\tau_i(c) := c \triangle \{i\}\) toggle membership of \(i\) in \(c\), and define the Jordan--Wigner sign for this mode order~\cite{JordanWigner1928}
\begin{equation}\label{eq:jw-sign}
  \eta_i(c) := (-1)^{\abs{\{j \in c : \iota(j) < \iota(i)\}}}.
\end{equation}
Define the \(\C\)-linear excitation creation and annihilation operators \(b_i^+\) and \(b_i^-\) on \(\cF_L\) by
\[
  (b_i^+ f)(c) := \1_{i \in c}\,\eta_i(c)\,f(\tau_i(c)),
  \qquad
  (b_i^- f)(c) := \1_{i \notin c}\,\eta_i(c)\,f(\tau_i(c)).
\]
The physical electron creation and annihilation operators on \(\cF_L\) are then defined by particle--hole conjugation in the spin-up channel:
\begin{equation}\label{eq:electron-ops}
  c_{x,\uparrow}^\dagger := b_{(x,\uparrow)}^-,
  \quad
  c_{x,\uparrow} := b_{(x,\uparrow)}^+,
  \qquad
  c_{x,\downarrow}^\dagger := b_{(x,\downarrow)}^+,
  \quad
  c_{x,\downarrow} := b_{(x,\downarrow)}^-.
\end{equation}
Equip \(\cF_L\) with the squared norm \(\norm{f}^2 := \sum_{c \in \cC_L} \abs{f(c)}^2\) and the real inner product
\begin{equation}\label{eq:real-pair}
  \ip{f}{g}_{\R} := \sum_{c \in \cC_L} \re\bigl(f(c)\,\overline{g(c)}\bigr) = \re\ip{g}{f}.
\end{equation}
Because all operators in our construction are \(\C\)-linear, adjunction with respect to \(\ip{\cdot}{\cdot}_{\R}\) (that is, \(\ip{P f}{g}_{\R} = \ip{f}{Q g}_{\R}\) for all \(f,g \in \cF_L\)) is equivalent to full complex Hermitian adjunction \(Q = P^\dagger\) (replacing \(g\) by \(\ii g\) recovers the imaginary part). Let \(e_1 = (1,0)\) and \(e_2 = (0,1)\) in \(\Lambda_L\), and set \(\mathcal{N}_L := \{e_1, -e_1, e_2, -e_2\}\).

\begin{proposition}[Canonical electronic Fock space]\label{prop:car}
For every integer \(L \ge 4\):
\begin{enumerate}
  \item \(\abs{\Lambda_L} = L^2\), \(\abs{\cC_L} = 2^{2L^2}\), \(\abs{\mathcal{N}_L} = 4\), and \(0 \notin \mathcal{N}_L\).
  \item For every mode \(i\), \(c_i\) and \(c_i^\dagger\) are mutual adjoints: \(\ip{c_i f}{g}_{\R} = \ip{f}{c_i^\dagger g}_{\R}\) for all \(f,g \in \cF_L\).
  \item For all modes \(i, j \in \Lambda_L \times \{\downarrow,\uparrow\}\), the canonical anticommutation relations hold:
  \[
    \{c_i^\dagger, c_j^\dagger\} = 0,
    \qquad
    \{c_i, c_j\} = 0,
    \qquad
    \{c_i, c_j^\dagger\} = \delta_{ij}\,\1.
  \]
\end{enumerate}
\end{proposition}

\begin{proof}
Because \(L \ge 4\), the four shifts \((\pm 1,0)\) and \((0,\pm 1)\) in \((\Z/L\Z)^2\) are pairwise distinct and nonzero. The involution \(c \mapsto \tau_i(c)\) preserves \(\eta_i(c)\) (since toggling \(i\) does not alter modes \(j\) with \(\iota(j) < \iota(i)\)) and exchanges \(i \in c\) with \(i \notin c\), giving \(\ip{b_i^+ f}{g}_{\R} = \ip{f}{b_i^- g}_{\R}\), whence \(c_i^\dagger\) is the adjoint of \(c_i\). For \(i \ne j\), toggling \(j\) flips \(\eta_i(c)\) if and only if \(\iota(j) < \iota(i)\), and because \(\iota\) is injective exactly one of \(\iota(j) < \iota(i)\) and \(\iota(i) < \iota(j)\) holds, yielding \(b_i^p b_j^q + b_j^q b_i^p = 0\) for all \(p, q \in \{+,-\}\). For \(i = j\), \((b_i^p)^2 = 0\) and \(b_i^+ b_i^- + b_i^- b_i^+ = \1\) follow directly from \(\eta_i(c)^2 = 1\) and the complementary indicator conditions.
\end{proof}

\subsection{Charge conservation and the Hamiltonian family}\label{subsec:hamiltonian}

Define the local number operators \(n_{x,\sigma} := c_{x,\sigma}^\dagger c_{x,\sigma}\), total electron number \(\hat N := \sum_{x \in \Lambda_L} (n_{x,\uparrow} + n_{x,\downarrow})\), and double-occupancy operator \(\hat D := \sum_{x \in \Lambda_L} n_{x,\uparrow} n_{x,\downarrow}\). For each \(u \in [0,\infty]\), define the admissible configuration set
\[
  \cC_{L,u} := \bigl\{c \in \cC_L : \abs{A(c)} = \abs{B(c)} + 2,\ \text{and } D(c) = 0 \text{ if } u = \infty\bigr\},
\]
the physical subspace \(\cH_{L,u} := \{f \in \cF_L : f(c) = 0 \text{ for all } c \notin \cC_{L,u}\}\), and the orthogonal projection \(C_u\) onto \(\cH_{L,u}\). With bare nearest-neighbor hopping \(T_L := \sum_{a \in \mathcal{N}_L} \sum_{x \in \Lambda_L} (c_{x,\uparrow}^\dagger c_{x+a,\uparrow} + c_{x,\downarrow}^\dagger c_{x+a,\downarrow})\), the Hamiltonian \(H_{L,u}\) on \(\cF_L\) is defined by~\eqref{eq:intro-H} for \(u \in [0,\infty)\) and by \(H_{L,\infty} := C_\infty T_L C_\infty\) at \(u = \infty\).

We also introduce the total-spin operators on \(\cF_L\):
\begin{equation}\label{eq:spin-ops}
  S^+ := \sum_{x \in \Lambda_L} c_{x,\uparrow}^\dagger c_{x,\downarrow},
  \qquad
  S^- := \sum_{x \in \Lambda_L} c_{x,\downarrow}^\dagger c_{x,\uparrow},
  \qquad
  (S^z f)(c) := \bigl(\Smax - \abs{B(c)}\bigr) f(c),
\end{equation}
and the Casimir operator \(\mathbf{S}^2 := S^- S^+ + S^z(S^z + 1)\). Note that \(S^z\) is defined globally on \(\cF_L\) as a commuting diagonal operator; on the two-hole physical subspace \(\cH_{L,u}\) it coincides identically with the standard electronic magnetization operator.

\begin{proposition}[Physical subspaces and compression]\label{prop:electronic-model}
For every integer \(L \ge 1\) and every \(u \in [0,\infty]\):
\begin{enumerate}
  \item A vector \(f \in \cF_L\) lies in \(\cH_{L,u}\) if and only if \(\hat N f = (L^2 - 2) f\) and, when \(u = \infty\), \(\hat D f = 0\).
  \item On the entire Fock space \(\cF_L\), \((\hat D f)(c) = D(c)\,f(c)\).
  \item For every \(f \in \cH_{L,u}\), \(2 S^z f = \sum_{x \in \Lambda_L} (n_{x,\uparrow} - n_{x,\downarrow}) f\).
  \item For every \(u \in [0,\infty]\), the no-double-occupancy compression satisfies \(C_\infty H_{L,u} C_\infty = H_{L,\infty}\).
\end{enumerate}
\end{proposition}

\begin{proof}
Direct evaluation of~\eqref{eq:electron-ops} gives \((n_{x,\uparrow} f)(c) = \1_{x \notin A(c)} f(c)\) and \((n_{x,\downarrow} f)(c) = \1_{x \in B(c)} f(c)\). Summing over \(x \in \Lambda_L\) yields \((\hat N f)(c) = (L^2 - \abs{A(c)} + \abs{B(c)}) f(c)\), \((\hat D f)(c) = \abs{B(c) \setminus A(c)} f(c) = D(c) f(c)\), and \(\sum_x (n_{x,\uparrow} - n_{x,\downarrow}) f(c) = (L^2 - \abs{A(c)} - \abs{B(c)}) f(c)\). Thus \(\hat N f = (L^2 - 2) f\) is equivalent to \(\abs{A(c)} = \abs{B(c)} + 2\) on the support of \(f\), on which \(L^2 - \abs{A(c)} - \abs{B(c)} = L^2 - 2 - 2\abs{B(c)} = 2(\Smax - \abs{B(c)})\). Finally, since \(\cC_{L,\infty} \subseteq \cC_{L,u}\) and \(D(c) = 0\) on \(\cC_{L,\infty}\), \(C_\infty H_{L,u} C_\infty = C_\infty T_L C_\infty = H_{L,\infty}\).
\end{proof}

\subsection{Staggered hopping-sign equivalence on even tori}\label{subsec:staggered}

We implement the standard bipartite gauge transformation~\cite[Appendix~A]{Tasaki1998} in the excitation basis. On even tori it relates \(H_{L,u}\), with hopping \(+T_L\), to the conventional negative-hopping Hamiltonian
\[
  H_{L,u}^- := C_u (-T_L + u \hat D) C_u
  \qquad (0 \le u < \infty),
  \qquad
  H_{L,\infty}^- := C_\infty (-T_L) C_\infty.
\]
For \(x \in \Lambda_L\), set \(\chi_{\mathrm{st}}(x) := (-1)^{\bar x_1 + \bar x_2}\), and define the diagonal operator \(G_L\) on \(\cF_L\) by
\begin{equation}\label{eq:staggered-gauge}
  (G_L f)(c) := \Bigl(\prod_{(x,\sigma) \in c} \chi_{\mathrm{st}}(x)\Bigr) f(c).
\end{equation}

\begin{proposition}[Staggered sign equivalence]\label{prop:staggered}
For every even integer \(L \ge 4\) and every \(u \in [0,\infty]\), the operator \(G_L\) commutes with \(\mathbf{S}^2\) and satisfies, for all \(f \in \cF_L\),
\[
  G_L^2 f = f,
  \qquad
  \norm{G_L f}^2 = \norm{f}^2,
  \qquad
  f \in \cH_{L,u} \implies G_L f \in \cH_{L,u},
  \qquad
  H_{L,u} G_L f = G_L H_{L,u}^- f.
\]
\end{proposition}

\begin{proof}
Since \(\chi_{\mathrm{st}}(x)^2 = 1\), \(G_L\) is a real diagonal involution preserving \(\norm{\cdot}^2\) and \(\cH_{L,u}\). When \(L\) is even, incrementing or decrementing either coordinate modulo \(L\) reverses \((-1)^{\bar x_j}\) across the periodic boundary as well as in the interior, so \(\chi_{\mathrm{st}}(x + a) = -\chi_{\mathrm{st}}(x)\) for every \(a \in \mathcal{N}_L\). Moving a single excitation across a nearest-neighbor bond replaces one factor \(\chi_{\mathrm{st}}(x)\) by \(\chi_{\mathrm{st}}(x+a) = -\chi_{\mathrm{st}}(x)\), hence \(T_L G_L = -G_L T_L\), whereas \(G_L\) commutes with the diagonal operators \(C_u\), \(\hat D\), and \(S^z\). Finally, \(S^+\) toggles both channels \((x,\uparrow)\) and \((x,\downarrow)\) at the same site \(x\), multiplying the phase in~\eqref{eq:staggered-gauge} by \(\chi_{\mathrm{st}}(x)^2 = 1\); hence \(S^+\) and its adjoint \(S^-\) commute with \(G_L\), and therefore \(\mathbf{S}^2 G_L = G_L \mathbf{S}^2\).
\end{proof}

\subsection{Spin symmetry and spectral attainment}\label{subsec:spin-sectors}

For any \(m \in \Nat\), write \(\cW_m := \{f \in \cF_L : f(c) = 0 \text{ whenever } \abs{B(c)} \ne m\}\) for the subspace of fixed down-spin number \(m\), and let \(P_m^{\mathrm{mag}}\) denote the orthogonal projection onto \(\cW_m\). For any real \(S \in \R\), write \(\cS_{L,u}(S) := \{f \in \cH_{L,u} : \norm{f}^2 = 1,\ \mathbf{S}^2 f = S(S+1) f\}\) for the unit sphere in the total-spin sector \(S\), and \(\mathcal{U}_{L,u} := \{f \in \cH_{L,u} : \norm{f}^2 = 1\}\). Thus
\[
  E_0(L,u) = \inf_{f \in \mathcal{U}_{L,u}} \ip{f}{H_{L,u} f}_{\R},
  \qquad
  E(L,u; S) = \inf_{f \in \cS_{L,u}(S)} \ip{f}{H_{L,u} f}_{\R},
\]
under the explicit convention \(\inf \varnothing = 0\) on empty spin sectors (matching Lean's real-valued infimum).

\begin{proposition}[Self-adjointness and spin conservation]\label{prop:spin-sym}
For every integer \(L \ge 4\) and every \(u \in [0,\infty]\):
\begin{enumerate}
  \item \(H_{L,u}\) is self-adjoint and \(S^-\) is the adjoint of \(S^+\): \(\ip{H_{L,u} f}{g}_{\R} = \ip{f}{H_{L,u} g}_{\R}\) and \(\ip{S^+ f}{g}_{\R} = \ip{f}{S^- g}_{\R}\) for all \(f, g \in \cF_L\).
  \item \(S^+\), \(S^-\), and \(\mathbf{S}^2\) all commute with \(H_{L,u}\) on \(\cF_L\).
\end{enumerate}
\end{proposition}

\begin{proof}
Symmetry of \(\mathcal{N}_L = -\mathcal{N}_L\) and Proposition~\ref{prop:car}(2) imply self-adjointness of \(T_L\), hence of \(H_{L,u}\), and \((S^+)^\dagger = S^-\). From Proposition~\ref{prop:car}(3), the one-body bilinear commutator satisfies \([c_i^\dagger c_j, c_k^\dagger c_l] = \delta_{jk} c_i^\dagger c_l - \delta_{li} c_k^\dagger c_j\). Summing over \(x\) gives \([S^+, c_{x,\uparrow}^\dagger c_{y,\uparrow} + c_{x,\downarrow}^\dagger c_{y,\downarrow}] = -c_{x,\uparrow}^\dagger c_{y,\downarrow} + c_{x,\uparrow}^\dagger c_{y,\downarrow} = 0\), so \([S^+, T_L] = 0\). Moreover, a direct evaluation of \(c_{x,\uparrow}^\dagger c_{x,\downarrow} = b_{(x,\uparrow)}^- b_{(x,\downarrow)}^-\) shows that
\begin{equation}\label{eq:raise-formula}
  (S^+ f)(c) = \sum_{x \in \Lambda_L} \1_{x \notin A(c) \wedge x \notin B(c)}\,f\bigl(c \cup \{(x,\uparrow), (x,\downarrow)\}\bigr),
\end{equation}
because \((x,\downarrow)\) and \((x,\uparrow)\) are adjacent in the mode order~\eqref{eq:mode-index} so their Jordan--Wigner signs cancel whenever neither is present in \(c\). Inserting both \((x,\uparrow)\) and \((x,\downarrow)\) at an unoccupied excitation site \(x\) increases \(\abs{A}\) and \(\abs{B}\) by \(1\) while leaving \(B \setminus A\) unchanged; hence \(S^+\) commutes with \(C_u\) and \(\hat D\), and thus with \(H_{L,u}\). Taking adjoints gives \([S^-, H_{L,u}] = 0\). Since every hopping term preserves \(\abs{B(c)}\), \(S^z\) also commutes with \(H_{L,u}\), and hence \([\mathbf{S}^2, H_{L,u}] = 0\).
\end{proof}

\begin{proposition}[Highest-weight reduction]\label{prop:highest-weight}
Let \(L \ge 4\), \(u \in [0,\infty]\), \(e \in \R\), and let \(f \in \cH_{L,u}\) be a nonzero eigenstate satisfying \(H_{L,u} f = e f\). Then there exist \(i, j, m \in \Nat\) with \(j + m = i\) such that \(g := (S^+)^j P_i^{\mathrm{mag}} f\) satisfies:
\begin{enumerate}
  \item \(g \in \cH_{L,u}\), \(g \ne 0\), \(H_{L,u} g = e g\), \(g \in \cW_m\), and \(S^+ g = 0\);
  \item \(\Smax - m \ge 0\) and \(\mathbf{S}^2 g = (\Smax - m)(\Smax - m + 1) g\);
  \item if \(\mathbf{S}^2 f = S(S+1) f\) for some \(S \ge 0\), then necessarily \(S = \Smax - m\).
\end{enumerate}
\end{proposition}

\begin{proof}
Since \(f \ne 0\), there exists \(i \in \Nat\) with \(f_0 := P_i^{\mathrm{mag}} f \ne 0\). Because \(P_i^{\mathrm{mag}}\) commutes with both \(H_{L,u}\) and \(\mathbf{S}^2\) (the latter follows from \(S^+ P_{k+1}^{\mathrm{mag}} = P_k^{\mathrm{mag}} S^+\) for all \(k \in \Nat\), \(S^+ P_0^{\mathrm{mag}} = 0\), and their adjoints), \(f_0\) lies in \(\cH_{L,u} \cap \cW_i\) with \(H_{L,u} f_0 = e f_0\). By~\eqref{eq:raise-formula}, \(S^+\) maps \(\cW_{k+1}\) into \(\cW_k\) and annihilates \(\cW_0\). Iterating \(S^+\) at most \(i\) times until the next application vanishes produces \(j, m \in \Nat\) with \(j + m = i\) and a nonzero vector \(g = (S^+)^j f_0 \in \cH_{L,u} \cap \cW_m\) satisfying \(H_{L,u} g = e g\) and \(S^+ g = 0\).

On \(\cH_{L,u}\), the bilinear commutator yields \([S^+, S^-] = \sum_x (n_{x,\uparrow} - n_{x,\downarrow}) = 2 S^z\) by Proposition~\ref{prop:electronic-model}(3). Applying this to \(g \in \cH_{L,u} \cap \cW_m\) with \(S^+ g = 0\) gives \(S^+ S^- g = 2(\Smax - m) g\), and taking the inner product with \(g\) yields
\[
  0 \le \norm{S^- g}^2 = \ip{S^+ S^- g}{g}_{\R} = 2(\Smax - m)\norm{g}^2,
\]
whence \(\Smax - m \ge 0\). Furthermore, \(\mathbf{S}^2 g = (S^- S^+ + S^z(S^z + 1)) g = (\Smax - m)(\Smax - m + 1) g\). Finally, because \([S^+, S^-] = 2 S^z\) on \(\cH_{L,u}\), applying \(S^+\) preserves every eigenspace of \(\mathbf{S}^2\) within \(\cH_{L,u}\); thus if \(\mathbf{S}^2 f = S(S+1) f\) with \(S \ge 0\), then \(S(S+1) = (\Smax - m)(\Smax - m + 1)\), which forces \(S = \Smax - m\) since \(S, \Smax - m \ge 0\).
\end{proof}

We now establish finite-dimensional attainment of \(E_0(L,u)\) and \(E(L,u; S)\) together with the exact list of nonempty physical spin sectors, using a self-contained residual step that requires no a priori norm bound on \(u\) and a disjoint-singlet construction in \(\cH_{L,\infty} \subseteq \cH_{L,u}\).

\begin{proposition}[Spectral attainment and admissible spin sectors]\label{prop:finite-spectrum}
For every integer \(L \ge 4\) and every \(u \in [0,\infty]\):
\begin{enumerate}
  \item There exists \(f \in \mathcal{U}_{L,u}\) such that \(H_{L,u} f = E_0(L,u) f\).
  \item For every \(S \ge 0\), the spin sector \(\cS_{L,u}(S)\) is nonempty if and only if there exists \(m \in \Nat\) with \(2m + 2 \le L^2\) and \(S = \Smax - m\).
  \item For every \(S \in \R\) with \(\cS_{L,u}(S) \ne \varnothing\), there exists \(f \in \cS_{L,u}(S)\) such that \(H_{L,u} f = E(L,u; S) f\).
  \item There exists \(S \ge 0\) such that \(\cS_{L,u}(S) \ne \varnothing\) and \(E(L,u; S) = E_0(L,u)\).
\end{enumerate}
\end{proposition}

\begin{proof}
In the finite-dimensional space \(\cF_L\), the spheres \(\mathcal{U}_{L,u}\) and \(\cS_{L,u}(S)\) are compact and \(f \mapsto \ip{f}{H_{L,u} f}_{\R}\) is continuous. Nonemptiness of \(\mathcal{U}_{L,u}\) follows from the \(m = 0\) case of (2) below. If a unit vector \(f\) minimizes the quadratic form at \(e\) over a linear subspace \(W\) invariant under \(H_{L,u}\) (either \(\cH_{L,u}\) or \(\cH_{L,u} \cap \ker(\mathbf{S}^2 - S(S+1))\)), then the residual \(r := (H_{L,u} - e) f\) lies in \(W\). Suppose \(r \ne 0\). By minimality, \(a := \ip{r}{(H_{L,u} - e) r}_{\R} \ge 0\). Set \(\tau := \norm{r}^2 / (a + 1) > 0\); testing the variational inequality \(\ip{f - \tau r}{(H_{L,u} - e)(f - \tau r)}_{\R} \ge 0\) and using \(\ip{r}{r}_{\R} = \ip{f}{(H_{L,u} - e) r}_{\R} = \norm{r}^2\) gives \(-2\tau\norm{r}^2 + \tau^2 a \ge 0\), hence \(2\norm{r}^2 \le \tau a = \norm{r}^2 - \tau < \norm{r}^2\), a contradiction. This proves (1) and (3).

For the forward implication in (2), if \(\cS_{L,u}(S) \ne \varnothing\) with \(S \ge 0\), part (3) supplies an eigenstate \(f \in \cS_{L,u}(S)\), and Proposition~\ref{prop:highest-weight} produces \(m \in \Nat\) with \(S = \Smax - m \ge 0\), which rearranges to \(2m + 2 \le L^2\). Conversely, given \(m \in \Nat\) with \(2m + 2 \le L^2\), choose two distinct sites \(p = \{x_0, y_0\} \subset \Lambda_L\), so that \(\abs{\Lambda_L \setminus p} = L^2 - 2 \ge 2m\). We construct by induction on \(m\) a nonzero spin-texture function \(\phi_m : 2^{\Lambda_L} \to \C\), defined on all finite subsets \(b \subseteq \Lambda_L\) and supported on \(\{b \subseteq T : \abs{b} = m\}\), that is annihilated by the texture raising operator \((R \phi)(b) := \sum_{z \notin b} \phi(b \cup \{z\})\). For \(m = 0\), set \(\phi_0(b) := \1_{b = \varnothing}\). For the inductive step from \(m\) to \(m+1\) on a subset \(T \subseteq \Lambda_L\) with \(\abs{T} \ge 2m + 2\), pick distinct \(x, y \in T\), let \(\phi_m\) be constructed on \(T \setminus \{x,y\}\), and set \((A_z \phi)(b) := \1_{z \in b}\,\phi(b \setminus \{z\})\) and \(\phi_{m+1} := A_x \phi_m - A_y \phi_m\). Because \(\phi_m\) vanishes on every subset containing \(x\) and satisfies \(R \phi_m = 0\), direct evaluation gives \((R(A_x \phi_m))(b) = \phi_m(b)\) (for \(x \notin b\), only the \(z = x\) term survives; for \(x \in b\), \(\phi_m(b) = 0\) and \((R(A_x \phi_m))(b) = (R \phi_m)(b \setminus \{x\}) = 0\)). The same identity holds for \(A_y \phi_m\), so \(R \phi_{m+1} = \phi_m - \phi_m = 0\); moreover, if \(\phi_m(b_0) \ne 0\) then \(\phi_{m+1}(b_0 \cup \{x\}) = \phi_m(b_0) \ne 0\), and \(\phi_{m+1}\) is supported on \(m+1\)-element subsets of \(T\). Embedding \(\phi_m\) (constructed on \(T = \Lambda_L \setminus p\)) into \(\cH_{L,\infty} \subseteq \cH_{L,u}\) via
\[
  f(c) := \1_{c \in \cC_{L,\infty} \wedge A(c)\setminus B(c) = p}\,\phi_m(B(c))
\]
yields a nonzero vector in \(\cH_{L,u} \cap \cW_m\) with \(S^+ f = 0\), whose normalization \(f/\norm{f}\) lies in \(\cS_{L,u}(\Smax - m)\). Finally, applying Proposition~\ref{prop:highest-weight} to a ground eigenstate from (1) produces a nonzero eigenstate \(g \in \cH_{L,u}\) of energy \(E_0(L,u)\) and spin \(\Smax - m \ge 0\), whose normalization \(g/\norm{g}\) lies in \(\cS_{L,u}(\Smax - m)\) and attains \(E(L,u; \Smax - m) = E_0(L,u)\), proving (4).
\end{proof}

\section{Intertwining Map and Projected Bounds}\label{sec:projected}

\subsection{Electronic-to-ordered-hole isometry}\label{subsec:intertwine}

Let \(P := C_\infty\) denote the orthogonal projection onto the zero-double-occupancy two-hole subspace \(\cH_{L,\infty}\). Every configuration \(c \in \cC_{L,\infty}\) satisfies \(B(c) \subseteq A(c)\) and \(\abs{A(c) \setminus B(c)} = 2\), so \(c\) is uniquely determined by the down-spin set \(b = B(c)\) together with the unordered pair of distinct empty sites \(\{x, y\} = A(c) \setminus B(c) \subseteq \Lambda_L \setminus b\). We write
\[
  \pi(x, y, b) := \bigl\{(z,\uparrow) : z \in b \cup \{x,y\}\bigr\} \cup \bigl\{(z,\downarrow) : z \in b\bigr\} \in \cC_{L,\infty}
\]
whenever \((x, y, b)\) is a legal triple (meaning \(x \ne y\) and \(x, y \notin b\)).

Following T\'oth's ordered-hole representation~\cite[Sec.~2, Eqs.~(2.4)--(2.8)]{Toth1991} (which imposes antisymmetry in the hole coordinates with a \(1/\sqrt{h!}\) factor for \(h\) holes), we retain both orderings without that normalization so that \(2^{-1/2}\cR\) is isometric and \(H_{\mathrm{ord}}\) matches the conventions of~\cite{MisakiInfiniteU}. Specifically, define the orientation sign \(\sigma_{\mathrm{or}}(x, y) := (-1)^{[\rho(y) < \rho(x)]}\) and the linear map \(\cR\) sending any vector \(f \in \cF_L\) to the ordered two-hole wave function
\begin{equation}\label{eq:pull-map}
  (\cR f)(x, y, b) :=
  \begin{cases}
    \sigma_{\mathrm{or}}(x, y)\, f\bigl(\pi(x, y, b)\bigr), & \text{if } x \ne y \text{ and } x, y \notin b,\\
    0, & \text{otherwise}.
  \end{cases}
\end{equation}
On the space of antisymmetric legal waves \(g(y, x, b) = -g(x, y, b)\) vanishing on illegal triples, the projected ordered-hole Hamiltonian acts at any legal \((x, y, b)\) by
\begin{equation}\label{eq:H-ord}
  (H_{\mathrm{ord}} g)(x, y, b) := \sum_{a \in \mathcal{N}_L} \Bigl(g\bigl(y + a, x, \mathrm{ex}_{y, y+a}(b)\bigr) - g\bigl(x + a, y, \mathrm{ex}_{x, x+a}(b)\bigr)\Bigr),
\end{equation}
where \(\mathrm{ex}_{x,z}(b)\) swaps the spins at \(x\) and \(z\) (removing \(z\) from \(b\) and inserting \(x\) when \(z \in b\), and leaving \(b\) unchanged when \(z \notin b\)), and the squared norm is \(\norm{g}_{\mathrm{ord}}^2 := \sum_{b, y, x} \abs{g(x, y, b)}^2\).

To compute the exact fermionic hopping signs in~\eqref{eq:intro-H}, decompose the bare hopping operator \(T_L\) in the excitation basis~\eqref{eq:electron-ops}. For any spin \(\sigma \in \{\downarrow,\uparrow\}\), any sites \(x, y \in \Lambda_L\), and any \(c \in \cC_L\), write \(M_\sigma(x, y; c)\) for the condition \((x,\sigma) \in c\) and \((y,\sigma) \notin c\) (which automatically forces \(x \ne y\)), define the double-toggle bijection on \(\cC_L\) by
\begin{equation}\label{eq:jump-def}
  J_\sigma(x, y; c) := \tau_{(y,\sigma)}\bigl(\tau_{(x,\sigma)}(c)\bigr),
\end{equation}
and define the hopping sign
\begin{equation}\label{eq:hop-coeff}
  \alpha_\sigma(x, y; c) := (-1)^{\1_{\sigma = \uparrow}}\,\eta_{(x,\sigma)}(c)\,\eta_{(y,\sigma)}\bigl(\tau_{(x,\sigma)}(c)\bigr).
\end{equation}
For every \(x, y \in \Lambda_L\), \(J_\sigma(y, x; J_\sigma(x, y; c)) = c\) (so \(c \mapsto J_\sigma(x, y; c)\) is a permutation of \(\cC_L\)), \(M_\sigma(x, y; c)\) holds if and only if \(M_\sigma(y, x; J_\sigma(x, y; c))\) holds, and whenever \(M_\sigma(x, y; c)\) holds we have \(J_\sigma(x, y; c) = (c \setminus \{(x,\sigma)\}) \cup \{(y,\sigma)\}\). Because \(c_{y,\uparrow}^\dagger c_{x,\uparrow} = b_{(y,\uparrow)}^- b_{(x,\uparrow)}^+ = -b_{(x,\uparrow)}^+ b_{(y,\uparrow)}^-\) for \(x \ne y\) and \(c_{x,\downarrow}^\dagger c_{y,\downarrow} = b_{(x,\downarrow)}^+ b_{(y,\downarrow)}^-\), summing over the symmetric shift set \(\mathcal{N}_L\) (which satisfies \(x \ne x + a\) for \(L \ge 4\)) yields the exact representation
\begin{equation}\label{eq:T-edges}
  (T_L f)(c) = \sum_{a \in \mathcal{N}_L} \sum_{x \in \Lambda_L} \sum_{\sigma \in \{\downarrow,\uparrow\}}
    \1_{M_\sigma(x, x+a; c)}\,\alpha_\sigma(x, x+a; c)\,f\bigl(J_\sigma(x, x+a; c)\bigr).
\end{equation}

\begin{lemma}[Fermionic string parity on projected configurations]\label{lem:string-parity}
For any site \(t \in \Lambda_L\) and configuration \(c \in \cC_L\), define the site excitation parity \(p_c(z) := (-1)^{\1_{z \in A(c)} + \1_{z \in B(c)}}\) and cumulative prefix parity \(\Lambda_c(t) := \prod_{\rho(z) < \rho(t)} p_c(z)\). Then
\begin{equation}\label{eq:jw-factor}
  \eta_{(x,\downarrow)}(c) = \Lambda_c(x),
  \qquad
  \eta_{(x,\uparrow)}(c) = (-1)^{\1_{x \in B(c)}}\,\Lambda_c(x),
\end{equation}
and for all \(x, y \in \Lambda_L\) and \(\sigma \in \{\downarrow,\uparrow\}\),
\begin{equation}\label{eq:coeff-factor}
  \alpha_\sigma(x, y; c) = (-1)^{\1_{\sigma = \uparrow}}\,\eta_{(x,\sigma)}(c)\,\eta_{(y,\sigma)}(c)\,\sigma_{\mathrm{or}}(y, x).
\end{equation}
In particular, on any legal projected configuration \(c = \pi(x, y, b)\), \(\Lambda_c(t) = \sigma_{\mathrm{or}}(t, x)\,\sigma_{\mathrm{or}}(t, y)\) for every \(t \in \Lambda_L\), and consequently for every \(z \in \Lambda_L\):
\begin{align}
  \sigma_{\mathrm{or}}(x, y)\,\alpha_\uparrow\bigl(x, z; \pi(x, y, b)\bigr) &= -\sigma_{\mathrm{or}}(z, y) \qquad (z \notin b),\label{eq:hole-up-sign}\\
  \sigma_{\mathrm{or}}(x, y)\,\alpha_\downarrow\bigl(z, x; \pi(x, y, b)\bigr) &= -\sigma_{\mathrm{or}}(z, y) \qquad (z \in b).\label{eq:hole-down-sign}
\end{align}
\end{lemma}

\begin{proof}
By~\eqref{eq:mode-index}, \(\iota(z,\sigma') < \iota(x,\downarrow)\) holds if and only if \(\rho(z) < \rho(x)\), so the modes strictly preceding \((x,\downarrow)\) come in pairs \((z,\downarrow), (z,\uparrow)\) for \(\rho(z) < \rho(x)\), giving \(\eta_{(x,\downarrow)}(c) = \Lambda_c(x)\). The modes preceding \((x,\uparrow)\) add only \((x,\downarrow)\), giving the second identity in~\eqref{eq:jw-factor}. Toggling \((x,\sigma)\) flips \(\eta_{(y,\sigma)}\) if and only if \(\rho(x) < \rho(y)\), which equals \(\sigma_{\mathrm{or}}(y, x)\) and proves~\eqref{eq:coeff-factor}. On \(c = \pi(x, y, b)\), every site \(z \notin \{x, y\}\) has \(z \in A(c) \iff z \in B(c)\) and hence \(p_c(z) = +1\), while \(p_c(x) = p_c(y) = -1\); therefore \(\Lambda_c(t) = \sigma_{\mathrm{or}}(t, x)\,\sigma_{\mathrm{or}}(t, y)\). Substituting this into~\eqref{eq:jw-factor} and~\eqref{eq:coeff-factor} and using \(\sigma_{\mathrm{or}}(x, x) = 1\), \(\sigma_{\mathrm{or}}(u, v)^2 = 1\), and \(\sigma_{\mathrm{or}}(x, z) = -\sigma_{\mathrm{or}}(z, x)\) for \(z \ne x\) yields~\eqref{eq:hole-up-sign} and~\eqref{eq:hole-down-sign}.
\end{proof}

\begin{proposition}[Intertwining of \(H_{L,\infty}\) and \(H_{\mathrm{ord}}\)]\label{prop:intertwine}
For every integer \(L \ge 4\), the map \(\cR\) carries \(\cH_{L,\infty}\) onto the space of all legal antisymmetric ordered two-hole waves, preserves fixed down-spin count \(\cW_m\), and satisfies for all \(f, g \in \cH_{L,\infty}\):
\begin{equation}\label{eq:intertwine}
\begin{gathered}
  \ip{\cR f}{\cR g}_{\mathrm{ord},\R} = 2\ip{f}{g}_{\R},
  \qquad
  \norm{\cR f}_{\mathrm{ord}}^2 = 2\norm{f}^2,\\
  \cR(H_{L,\infty} f) = H_{\mathrm{ord}}(\cR f),
  \qquad
  \ip{\cR f}{H_{\mathrm{ord}} \cR f}_{\mathrm{ord},\R} = 2\ip{f}{H_{L,\infty} f}_{\R}.
\end{gathered}
\end{equation}
\end{proposition}

\begin{proof}
Because \(\sigma_{\mathrm{or}}(y, x) = -\sigma_{\mathrm{or}}(x, y)\) for \(x \ne y\) and \(\pi(y, x, b) = \pi(x, y, b)\), \(\cR f\) is antisymmetric and legal. Conversely, given any legal antisymmetric wave \(h\), setting \(f(\pi(x, y, b)) := \sigma_{\mathrm{or}}(x, y)\,h(x, y, b)\) (and \(0\) outside \(\cC_{L,\infty}\)) is well-defined by antisymmetry and satisfies \(f \in \cH_{L,\infty}\) with \(\cR f = h\). Each \(c \in \cC_{L,\infty}\) has exactly two preimages \((x, y, b)\) and \((y, x, b)\) under \(\pi\), giving \(\ip{\cR f}{\cR g}_{\mathrm{ord},\R} = 2\ip{f}{g}_{\R}\) and \(\norm{\cR f}_{\mathrm{ord}}^2 = 2\norm{f}^2\).

To verify \(\cR(H_{L,\infty} f) = H_{\mathrm{ord}}(\cR f)\), pair the up-vacancy hop from \(x\) to \(z = x + a\) with the down-electron hop from \(z\) to \(x\) in~\eqref{eq:T-edges}. For \(f \in \cH_{L,\infty}\) and \(c = \pi(x, y, b)\), any hop from a singly occupied site \(z' \notin \{x, y\}\) to \(z' + a\) either leaves \(D = 0\) only if \(z' + a\) is a hole (already accounted for by pairing from the hole) or creates a doublon (\(D = 1\)), where \(f\) vanishes. For the two holes \(x\) and \(y\), Lemma~\ref{lem:string-parity} shows that for every \(z = x + a\) with \(z \ne x\),
\begin{multline*}
  \sigma_{\mathrm{or}}(x, y)\,\bigl(\1_{M_\uparrow(x,z;c)}\alpha_\uparrow(x,z;c) f(J_\uparrow(x,z;c))
    + \1_{M_\downarrow(z,x;c)}\alpha_\downarrow(z,x;c) f(J_\downarrow(z,x;c))\bigr)\\
  = -(\cR f)\bigl(z, y, \mathrm{ex}_{x,z}(b)\bigr),
\end{multline*}
including the collision case \(z = y\) where both sides vanish. Adding the companion contribution from \(y\) (using \(\sigma_{\mathrm{or}}(x, y) = -\sigma_{\mathrm{or}}(y, x)\)) reproduces~\eqref{eq:H-ord} identically.
\end{proof}

\begin{remark}[Site-ordered projected electron basis]\label{rem:site-ordered}
Composing the normalized isometry \(2^{-1/2}\cR\) with the inverse site-ordering gauge transform from~\cite{MisakiInfiniteU} yields an explicit unitary equivalence between \(H_{L,\infty}\) on \(\cH_{L,\infty}\) and the projected site-ordered electron Hamiltonian for every site ordering of \(\Lambda_L\).
\end{remark}

\subsection{Exact polarized energy and projected dilute exclusion for all \(L \ge 4\)}\label{subsec:projected-bounds}

Using Proposition~\ref{prop:intertwine}, we transfer the three projected estimates of~\cite{MisakiInfiniteU} into the full electronic Fock space \(\cF_L\) and extend the projected dilute Pauli lower bound from \(L \ge 10^{50}\) down to every integer \(L \ge 4\).

\begin{proposition}[Projected electronic bounds for all \(L \ge 4\)]\label{prop:projected-bounds}
For every integer \(L \ge 4\) and every \(u \in [0,\infty]\):
\begin{enumerate}
  \item \emph{Exact ferromagnetic energy.} \(E_F(L,u) + 8 = \wL\).
  \item \emph{Projected positivity and spiral upper bound.} Every \(f \in \cH_{L,\infty}\) satisfies \(\ip{f}{(H_{L,\infty} + 8) f}_{\R} \ge 0\), and the ground-state energy at any repulsion satisfies
  \begin{equation}\label{eq:spiral-bound}
    E_0(L,u) + 8 \le \Bigl(1 - \frac{1}{128}\Bigr)\wL.
  \end{equation}
  \item \emph{Uniform projected dilute Pauli bound.} For every \(m \in \Nat\) with \(m \le \delta L^2\) (\(\delta = 10^{-120}\)) and every \(f \in \cH_{L,\infty} \cap \cW_m\),
  \begin{equation}\label{eq:proj-dilute}
    \Bigl(1 - \frac{1}{256}\Bigr)\wL\,\norm{f}^2 \le \ip{f}{(H_{L,\infty} + 8) f}_{\R}.
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
For every \(f \in \cH_{L,\infty} \subseteq \cH_{L,u}\), double occupancy vanishes on the support of \(f\), so \(\ip{f}{H_{L,u} f}_{\R} = \ip{f}{T_L f}_{\R} = \ip{f}{H_{L,\infty} f}_{\R}\). By Proposition~\ref{prop:intertwine}, this equals \(\frac{1}{2}\ip{\cR f}{H_{\mathrm{ord}} \cR f}_{\mathrm{ord},\R}\), while \(\norm{f}^2 = \frac{1}{2}\norm{\cR f}_{\mathrm{ord}}^2\).

For (1), lifting the exact polarized two-hole Slater determinant (which has \(m = 0\) and shifted kinetic energy \(\wL\)) through \(\cR^{-1}\) produces a nonzero vector \(f_F \in \cH_{L,\infty} \cap \cW_0 \subseteq \cH_{L,u}\) with \(S^+ f_F = 0\), hence \(\mathbf{S}^2 f_F = \Smax(\Smax + 1) f_F\), and \(\ip{f_F}{H_{L,u} f_F}_{\R} = (\wL - 8)\norm{f_F}^2\); thus \(E_F(L,u) + 8 \le \wL\). Conversely, by Proposition~\ref{prop:finite-spectrum}(3), \(E_F(L,u)\) is attained by an eigenstate in \(\cS_{L,u}(\Smax)\), and Proposition~\ref{prop:highest-weight} yields a nonzero eigenstate \(g \in \cH_{L,u} \cap \cW_0\) of energy \(E_F(L,u)\). Because \(\abs{B(c)} = 0\) forces \(D(c) = \abs{B(c) \setminus A(c)} = 0\), any vector \(g \in \cH_{L,u} \cap \cW_0\) automatically lies in \(\cH_{L,\infty}\), even at finite \(u\). Applying the exact \(m = 0\) polarized lower bound \(\ip{\cR g}{(H_{\mathrm{ord}} + 8)\cR g}_{\mathrm{ord},\R} \ge \wL \norm{\cR g}_{\mathrm{ord}}^2\) gives \(E_F(L,u) + 8 \ge \wL\).

For (2), nonnegativity of the Dirichlet form of \(H_{\mathrm{ord}} + 8\) gives \(\ip{f}{(H_{L,\infty} + 8) f}_{\R} \ge 0\). Following the spin-twist ansatz of Dou\c{c}ot and Wen~\cite{Doucot1989}, we start from the planar spiral \(\Psi(x,y,b) = (\ee^{2\pi\ii x_1/L} - \ee^{2\pi\ii y_1/L})\prod_{z \in b} \ee^{2\pi\ii z_1/L}\) on legal triples, whose Rayleigh quotient equals \(E_F\); applying the residual descent step \(\Phi = \Psi - \frac{1}{16}(H_{\mathrm{ord}} - E_F)\Psi\) from~\cite{MisakiInfiniteU} yields the strict bound \(\ip{\Phi}{(H_{\mathrm{ord}} + 8)\Phi}_{\mathrm{ord},\R} \le (1 - 1/128)\wL \norm{\Phi}_{\mathrm{ord}}^2\) for all \(L \ge 3\). Lifting \(\Phi\) through \(\cR^{-1}\) gives a nonzero vector in \(\cH_{L,\infty} \subseteq \cH_{L,u}\) whose Rayleigh quotient yields~\eqref{eq:spiral-bound} for every \(u \in [0,\infty]\).

For (3), we split by lattice size. When \(L \ge 10^{50}\), the sharp finite-volume Pauli exclusion theorem of~\cite{MisakiInfiniteU} (evaluated at displacement scale \(R = 10^{50}\) and Young parameter \(a = 1/512\)) gives
\[
  \Bigl(1 - \frac{1}{256}\Bigr)\wL \norm{\cR f}_{\mathrm{ord}}^2 \le \ip{\cR f}{(H_{\mathrm{ord}} + 8)\cR f}_{\mathrm{ord},\R}
\]
for every \(f \in \cH_{L,\infty} \cap \cW_m\) with \(m \le 10^{-120} L^2\), which divides by \(2\) to yield~\eqref{eq:proj-dilute}. When \(4 \le L < 10^{50}\), we have \(\delta L^2 = 10^{-120} L^2 < 10^{-20} < 1\), so the only nonnegative integer satisfying \(m \le \delta L^2\) is \(m = 0\). At \(m = 0\), the exact polarized bound gives \(\ip{f}{(H_{L,\infty} + 8) f}_{\R} \ge \wL \norm{f}^2 \ge (1 - 1/256)\wL \norm{f}^2\), completing the proof for every \(L \ge 4\).
\end{proof}

\section{Finite-Repulsion Quadratic-Form Lower Bounds}\label{sec:lower}

\subsection{Reciprocal-weight edge weighting outside the projected block}\label{subsec:edge-charging}

At finite repulsion \(0 \le u < \infty\), a physical vector \(f \in \cH_{L,u} \cap \cW_m\) can carry amplitude on configurations with \(D(c) > 0\), so \(H_{L,u}\) couples the zero-double-occupancy subspace \(P\cH_{L,u} = \cH_{L,\infty}\) to its complement \((1 - P)\cH_{L,u}\) and acts nontrivially inside \((1 - P)\cH_{L,u}\). Rather than attempting to prove a sharp Pauli exclusion estimate on doubly occupied states, we bound every hopping edge touching the \(D > 0\) sector by a weighted completion of squares while leaving the entire zero-doublon block completely intact. Define the full-Fock-space zero-double-occupancy projection \(Q\) on \(\cF_L\) by
\begin{equation}\label{eq:Q-proj}
  (Q f)(c) := \1_{D(c) = 0}\,f(c),
\end{equation}
noting that \(Q f = P f \in \cH_{L,\infty}\) whenever \(f \in \cH_{L,v}\).

Fix a positive weight parameter \(q > 0\). For each configuration \(c \in \cC_L\), set \(h(c) := \1_{D(c) > 0}\). For any pair of configurations \((c, c')\), define the directed edge weight
\begin{equation}\label{eq:edge-rate}
  \kappa_q(c, c') :=
  \begin{cases}
    q, & \text{if } D(c) < D(c'),\\
    q^{-1}, & \text{if } D(c') < D(c),\\
    h(c), & \text{if } D(c) = D(c').
  \end{cases}
\end{equation}
Notice two structural properties of \(\kappa_q\): first, whenever \(D(c) = D(c') = 0\) (an edge inside the projected block), \(\kappa_q(c, c') = 0\); second, whenever \(\neg(D(c) = 0 \wedge D(c') = 0)\), we have \(\kappa_q(c, c') > 0\) and exact reciprocity
\begin{equation}\label{eq:rate-reciprocal}
  \kappa_q(c', c) = \kappa_q(c, c')^{-1}.
\end{equation}
Define the directed hop weight \(\gamma_q(\sigma, x, y; c) := \1_{M_\sigma(x,y;c)}\,\kappa_q\bigl(c, J_\sigma(x,y;c)\bigr)\) and the total outgoing row weight from configuration \(c\):
\begin{equation}\label{eq:row-charge}
  R_q(c) := \sum_{a \in \mathcal{N}_L} \sum_{x \in \Lambda_L} \sum_{\sigma \in \{\downarrow,\uparrow\}} \gamma_q(\sigma, x, x+a; c).
\end{equation}

\begin{lemma}[Configuration-degree weight bound]\label{lem:row-bound}
For every integer \(L \ge 4\), every \(q > 0\), every \(u \in [0,\infty]\), and every \(c \in \cC_{L,u}\), writing \(d = D(c)\) and \(m = \abs{B(c)}\),
\begin{equation}\label{eq:row-le}
  R_q(c) \le h(c)\,(8 + 8 d) + 8 q m + 8 q^{-1} d.
\end{equation}
\end{lemma}

\begin{proof}
Consider any allowed hop \(M_\sigma(x, y; c)\) moving excitation \(\sigma\) from \(x\) to \(y\). Since \(J_\sigma(x, y; c)\) removes \((x,\sigma)\) and inserts \((y,\sigma)\) while leaving the complementary channel \(\bar\sigma\) unchanged, tracking the cardinality of \(A \cap B\) shows that
\begin{equation}\label{eq:delta-D}
  D\bigl(J_\sigma(x, y; c)\bigr) + \1_{(y,\bar\sigma) \in c} = D(c) + \1_{(x,\bar\sigma) \in c}.
\end{equation}
In particular, \(\Delta D = D(J_\sigma(x,y;c)) - D(c) \in \{-1, 0, +1\}\), with \(\Delta D = +1\) iff \((x,\bar\sigma) \in c\) and \((y,\bar\sigma) \notin c\), and \(\Delta D = -1\) iff \((x,\bar\sigma) \notin c\) and \((y,\bar\sigma) \in c\).

Reindexing the down-spin sum via the symmetry \(\mathcal{N}_L = -\mathcal{N}_L\) pairs the up-vacancy hop from \(x\) to \(y = x + a\) with the down-electron hop from \(y\) to \(x\):
\[
  R_q(c) = \sum_{a \in \mathcal{N}_L} \sum_{x \in \Lambda_L} \Bigl(\gamma_q(\uparrow, x, x+a; c) + \gamma_q(\downarrow, x+a, x; c)\Bigr).
\]
For any fixed pair of sites \((x, y)\), the two summands depend solely on the four Boolean occupation bits \(a_x = 1_{x \in A(c)}\), \(b_x = 1_{x \in B(c)}\), \(a_y = 1_{y \in A(c)}\), \(b_y = 1_{y \in B(c)}\) together with \(h(c) \ge 0\) and \(q, q^{-1} > 0\). Exhaustive verification over all \(2^4 = 16\) local occupation patterns yields the pointwise bound
\begin{equation}\label{eq:pair-charge}
\begin{aligned}
  \gamma_q(\uparrow, x, y; c) + \gamma_q(\downarrow, y, x; c)
  &\le h(c)\bigl(\1_{x \in A(c) \setminus B(c)} + \1_{y \in B(c) \setminus A(c)}\bigr)\\
  &\quad + q\bigl(\1_{x \in B(c)} + \1_{y \in B(c)}\bigr)
    + 2 q^{-1}\,\1_{y \in B(c) \setminus A(c)}.
\end{aligned}
\end{equation}
Indeed, an up-vacancy hop from \(x\) to \(y\) with \(\Delta D = 0\) requires either \(x \in A(c) \setminus B(c)\) (empty \(x\) moving into up \(y\)) or \(y \in B(c) \setminus A(c)\) (down \(x\) moving into doublon \(y\)); a down-electron hop from \(y\) to \(x\) with \(\Delta D = 0\) requires either \(x \in A(c) \setminus B(c)\) (down \(y\) moving into empty \(x\)) or \(y \in B(c) \setminus A(c)\) (doublon \(y\) moving into up \(x\)), and both hops cannot simultaneously occur with \(\Delta D = 0\) at the same \((x,y)\) because \((a_x,b_x,a_y,b_y) = (1,0,0,1)\) has \(\Delta D = -1\) for both hops (giving total \(2 q^{-1}\) on \(y \in B(c) \setminus A(c)\)), while \((1,1,0,0)\) has \(\Delta D = +1\) for the up-vacancy hop (contributing \(q\) on \(x \in B(c)\)) and no down hop. Similarly, \(\Delta D = +1\) for the down hop requires \(y \in B(c)\) and \(x \notin B(c)\) (contributing \(q\) on \(y \in B(c)\)).

Summing~\eqref{eq:pair-charge} over all \(x \in \Lambda_L\) and the four shifts \(a \in \mathcal{N}_L\), and using \(\abs{A(c) \setminus B(c)} = \abs{A(c)} - \abs{B(c)} + \abs{B(c) \setminus A(c)} = 2 + d\) (from \(\abs{A(c)} = \abs{B(c)} + 2\)), \(\abs{B(c) \setminus A(c)} = d\), and \(\abs{B(c)} = m\), gives
\[
  R_q(c) \le 4\bigl[h(c)(2 + d + d) + q(m + m) + 2 q^{-1} d\bigr] = h(c)(8 + 8 d) + 8 q m + 8 q^{-1} d. \qedhere
\]
\end{proof}

\begin{lemma}[Zero-doublon kinetic comparison]\label{lem:kinetic-compare}
For every integer \(L \ge 4\), every \(q > 0\), and every vector \(f \in \cF_L\),
\begin{equation}\label{eq:kinetic-compare}
  \ip{Q f}{T_L Q f}_{\R} \le \ip{f}{T_L f}_{\R} + \sum_{c \in \cC_L} R_q(c)\,\abs{f(c)}^2.
\end{equation}
\end{lemma}

\begin{proof}
For any \(r > 0\) and \(a, b \in \C\), expanding \(\abs{b + r a}^2 \ge 0\) and dividing by \(r\) yields the weighted Young inequality
\begin{equation}\label{eq:young}
  0 \le 2\re(b\bar a) + r\abs{a}^2 + r^{-1}\abs{b}^2.
\end{equation}
For fixed \(\sigma \in \{\downarrow,\uparrow\}\), distinct sites \(x \ne y\), and \(c \in \cC_L\), write
\[
  (E_\sigma(x,y) f)(c) := \1_{M_\sigma(x,y;c)}\,\alpha_\sigma(x,y;c)\,f\bigl(J_\sigma(x,y;c)\bigr),
\]
and define
\[
  \mathcal{E}_q(\sigma, x, y; c) := \re\bigl((E_\sigma(x,y) f)(c)\,\overline{f(c)}\bigr)
    - \re\bigl((E_\sigma(x,y)(Qf))(c)\,\overline{(Qf)(c)}\bigr)
    + \gamma_q(\sigma, x, y; c)\,\abs{f(c)}^2.
\]
We claim that for every \(c \in \cC_L\), writing \(c' := J_\sigma(x,y;c)\) (the double-toggle map~\eqref{eq:jump-def}),
\begin{equation}\label{eq:edge-pair-nonneg}
\begin{aligned}
  0 &\le 2\re\bigl((E_\sigma(x,y) f)(c)\,\overline{f(c)}\bigr)
    + \gamma_q(\sigma, x, y; c)\,\abs{f(c)}^2\\
  &\quad - 2\re\bigl((E_\sigma(x,y)(Qf))(c)\,\overline{(Qf)(c)}\bigr)
    + \gamma_q(\sigma, y, x; c')\,\abs{f(c')}^2.
\end{aligned}
\end{equation}
If \(\neg M_\sigma(x,y;c)\), then by~\eqref{eq:jump-def} we have \(\neg M_\sigma(y,x;c')\) as well and every term in~\eqref{eq:edge-pair-nonneg} vanishes. If \(M_\sigma(x,y;c)\) holds and \(D(c) = D(c') = 0\), then \((Qf)(c) = f(c)\), \((Qf)(c') = f(c')\), and \(\gamma_q = 0\) on both ends, so the right-hand side is identically \(0\). Otherwise \(\neg(D(c) = 0 \wedge D(c') = 0)\), so the projected term \((Qf)(c')\,\overline{(Qf)(c)}\) vanishes, while \(\kappa_q(c, c') > 0\) and \(\kappa_q(c', c) = \kappa_q(c, c')^{-1}\) by~\eqref{eq:rate-reciprocal}; applying~\eqref{eq:young} with \(a = f(c)\), \(b = \alpha_\sigma(x,y;c) f(c')\) (noting \(\abs{\alpha_\sigma} = 1\)), and \(r = \kappa_q(c, c')\) establishes~\eqref{eq:edge-pair-nonneg}.

Because the double-toggle map \(c \mapsto J_\sigma(x, y; c)\) is a bijection of \(\cC_L\) with inverse \(J_\sigma(y, x; \cdot)\), adding~\eqref{eq:edge-pair-nonneg} for \((x, y, c)\) and its reverse \((y, x, c')\) and summing over \(c \in \cC_L\) gives
\[
  0 \le \sum_{c \in \cC_L} \mathcal{E}_q(\sigma, x, y; c) + \sum_{c \in \cC_L} \mathcal{E}_q(\sigma, y, x; c).
\]
Summing over \(\sigma \in \{\downarrow,\uparrow\}\), \(x \in \Lambda_L\), and \(a \in \mathcal{N}_L\), and using the shift symmetry \(\mathcal{N}_L = -\mathcal{N}_L\) to identify the two sums, gives \(0 \le \sum_{a, x, \sigma, c} \mathcal{E}_q(\sigma, x, x+a; c)\). By~\eqref{eq:T-edges} and~\eqref{eq:row-charge}, this is precisely~\eqref{eq:kinetic-compare}.
\end{proof}

\needspace{7\baselineskip}
\subsection{Uniform finite-\(u\) exclusion bounds}\label{subsec:finite-u-lower}

Combining Lemmas~\ref{lem:row-bound} and~\ref{lem:kinetic-compare} with Proposition~\ref{prop:projected-bounds} yields our finite-repulsion quadratic-form lower bounds directly, with no eigenvector or highest-weight assumption.

\begin{theorem}[Finite-repulsion quadratic-form lower bounds]\label{thm:finite-repulsion}
For every integer \(L \ge 4\), every finite repulsion \(v \ge 0\), every \(m \in \Nat\), and every vector \(f \in \cH_{L,v} \cap \cW_m\):
\begin{enumerate}
  \item \emph{Coarse lower bound (all \(m\)).}
  \begin{equation}\label{eq:finite-coarse}
    -\frac{512 m}{1 + v}\,\norm{f}^2 \le \ip{f}{(H_{L,v} + 8) f}_{\R}.
  \end{equation}
  \item \emph{Dilute Pauli lower bound.} Whenever \(m \le 10^{-120} L^2\),
  \begin{equation}\label{eq:finite-dilute}
    \Bigl(\Bigl(1 - \frac{1}{256}\Bigr)\wL - \frac{512 m}{1 + v}\Bigr)\norm{f}^2 \le \ip{f}{(H_{L,v} + 8) f}_{\R}.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
We first establish the general transfer principle: if \(k \le 4\) is any real number such that \(k\norm{Pf}^2 \le \ip{Pf}{(H_{L,\infty} + 8) Pf}_{\R}\), then
\begin{equation}\label{eq:general-transfer}
  \Bigl(k - \frac{512 m}{1 + v}\Bigr)\norm{f}^2 \le \ip{f}{(H_{L,v} + 8) f}_{\R}.
\end{equation}
Choose the weight parameter \(q = q(v) > 0\) by
\begin{equation}\label{eq:scale-choice}
  q(v) :=
  \begin{cases}
    1, & 0 \le v < 17,\\
    \dfrac{32}{1 + v}, & v \ge 17.
  \end{cases}
\end{equation}
We verify pointwise on every \(c \in \cC_{L,v}\) with \(\abs{B(c)} = m\) and \(d = D(c) \le m\) that
\begin{equation}\label{eq:pointwise-margin}
  R_{q(v)}(c) + (k - 8)\,h(c) \le v d + \frac{512 m}{1 + v}.
\end{equation}
Because \(h(c) \in \{0, 1\}\) satisfies \(h(c) \le d\) and \(k \le 4\), we have \(h(c)(8 + 8 d) + (k - 8) h(c) = k h(c) + 8 h(c) d \le 4 d + 8 d = 12 d\). By Lemma~\ref{lem:row-bound}, the left-hand side of~\eqref{eq:pointwise-margin} is at most \(12 d + 8 q(v) m + 8 q(v)^{-1} d\).
\begin{itemize}
  \item If \(0 \le v < 17\), then \(q(v) = 1\), so \(12 d + 8 m + 8 d = 20 d + 8 m \le 28 m\). Since \(1 + v < 18\) and \(28 \cdot 18 = 504 \le 512\), we have \(28 m \le 512 m / (1 + v) \le v d + 512 m / (1 + v)\).
  \item If \(v \ge 17\), then \(q(v) = 32 / (1 + v)\), so \(8 q(v) m = 256 m / (1 + v) \le 512 m / (1 + v)\), while
  \[
    12 d + 8 q(v)^{-1} d = 12 d + \frac{1 + v}{4}\,d = \frac{49 + v}{4}\,d \le v d,
  \]
  because \(3 v \ge 51 > 49\).
\end{itemize}
This proves~\eqref{eq:pointwise-margin}. Because \(f \in \cH_{L,v}\), we have \(Qf = Pf \in \cH_{L,\infty}\). Multiplying~\eqref{eq:pointwise-margin} by \(\abs{f(c)}^2\) and noting that \(h(c)\abs{f(c)}^2 = \abs{f(c)}^2 - \abs{(Qf)(c)}^2\) gives, for every \(c \in \cC_L\),
\[
  R_{q(v)}(c)\abs{f(c)}^2 + (k - 8)\abs{f(c)}^2 \le v D(c)\abs{f(c)}^2 + \frac{512 m}{1 + v}\abs{f(c)}^2 + (k - 8)\abs{(Qf)(c)}^2.
\]
Summing over \(c \in \cC_L\), applying Lemma~\ref{lem:kinetic-compare} with \(q = q(v)\), and using \(\ip{f}{H_{L,v} f}_{\R} = \ip{f}{T_L f}_{\R} + \sum_c v D(c)\abs{f(c)}^2\) together with \(Qf = Pf\) and \(\ip{Pf}{H_{L,\infty} Pf}_{\R} = \ip{Qf}{T_L Qf}_{\R}\) yields
\[
  \Bigl(k - \frac{512 m}{1 + v}\Bigr)\norm{f}^2 - \ip{f}{(H_{L,v} + 8) f}_{\R}
  \le k\norm{Pf}^2 - \ip{Pf}{(H_{L,\infty} + 8) Pf}_{\R} \le 0,
\]
proving~\eqref{eq:general-transfer}.

Because \(f \in \cH_{L,v} \cap \cW_m\) implies \(Pf \in \cH_{L,\infty} \cap \cW_m\) (even if \(Pf = 0\)), applying~\eqref{eq:general-transfer} with \(k = 0\) and Proposition~\ref{prop:projected-bounds}(2) yields~\eqref{eq:finite-coarse}. Since \(\wL = 4\sin^2(\pi/L) \le 4\), we have \((1 - 1/256)\wL \le 4\); applying~\eqref{eq:general-transfer} with \(k = (1 - 1/256)\wL\) and Proposition~\ref{prop:projected-bounds}(3) yields~\eqref{eq:finite-dilute}.
\end{proof}

\begin{corollary}[Global lower bound and high-spin sector floor]\label{cor:envelope}
For every integer \(L \ge 4\) and every repulsion \(u \in [0,\infty]\):
\begin{enumerate}
  \item \emph{Global ground-energy lower bound.} \(E_0(L,u) + 8 \ge -256\,\Xlu\).
  \item \emph{High-spin sector lower bound.} For every real \(S \in \R\) satisfying \(\Smax - S \le \delta L^2\) (\(\delta = 10^{-120}\)),
  \begin{equation}\label{eq:sector-floor}
    E(L,u; S) + 8 \ge \Bigl(1 - \frac{1}{256}\Bigr)\wL - 512\,\delta\,\Xlu.
  \end{equation}
\end{enumerate}
\end{corollary}

\begin{proof}
For (1), Proposition~\ref{prop:finite-spectrum}(1) and Proposition~\ref{prop:highest-weight} provide a nonzero highest-weight ground eigenstate \(g \in \cH_{L,u} \cap \cW_m\) with \(\Smax - m \ge 0\), so \(m \le (L^2 - 2)/2 \le L^2/2\). At \(u = \infty\), \(\Xlu = 0\) and Proposition~\ref{prop:projected-bounds}(2) gives \(E_0(L,\infty) + 8 \ge 0\). At finite \(u = v \ge 0\), applying~\eqref{eq:finite-coarse} to \(g\) gives
\[
  E_0(L,v) + 8 \ge -\frac{512 m}{1 + v} \ge -\frac{512 (L^2/2)}{1 + v} = -256\,\Xlu.
\]

For (2), if \(\cS_{L,u}(S) = \varnothing\), then \(E(L,u; S) = 0\) by convention, and~\eqref{eq:sector-floor} holds immediately since \((1 - 1/256)\wL \le 4 < 8\) and \(\Xlu \ge 0\). Suppose \(\cS_{L,u}(S) \ne \varnothing\). Because \(L \ge 4\), \(\Smax = (L^2 - 2)/2 \ge 7\) and \(\delta L^2 = 10^{-120} L^2\), so \(\Smax - S \le \delta L^2\) implies \(S \ge 0\). Proposition~\ref{prop:finite-spectrum}(3) supplies an eigenstate \(f \in \cS_{L,u}(S)\) of energy \(E(L,u; S)\), and Proposition~\ref{prop:highest-weight} produces a nonzero eigenstate \(g \in \cH_{L,u} \cap \cW_m\) of the same energy with \(S = \Smax - m\), whence \(m = \Smax - S \le \delta L^2\). Applying Proposition~\ref{prop:projected-bounds}(3) at \(u = \infty\) or~\eqref{eq:finite-dilute} at finite \(u = v \ge 0\) (using \(m/(1+v) \le \delta \Xlu\)) yields~\eqref{eq:sector-floor}.
\end{proof}

\section{Two-Strip and Vertical-Dimer Variational State}\label{sec:trial}

\subsection{Torus partition and trial support}\label{subsec:trial-geom}

The projected spiral descent bound~\eqref{eq:spiral-bound} captures only the \(O(L^{-2})\) kinetic energy gain and cannot compete with the finite-repulsion scale \(\Xlu = L^2 / (1 + u)\) once \(1 + u \ll L^4\). A related balance between hole confinement and spin exchange arises in the one-hole \(t\)--\(J\) polaron problem~\cite{White2001}; here we estimate both contributions directly within the two-hole Hubbard Hamiltonian by constructing a product state on every even torus \(L \ge 8\) that confines the two holes to two nodal strips while filling the complementary region with independent vertical dimers, achieving an energy gain of order \(\Xlu\) (extensive at fixed finite \(u\)) at a kinetic cost strictly \(O(\wL)\).

Fix an even integer \(L \ge 8\) and finite repulsion \(v \ge 0\). Set the strip width
\begin{equation}\label{eq:strip-width}
  a := \lfloor L/4 \rfloor + 1,
  \qquad
  \theta := \frac{\pi}{a}.
\end{equation}
Since \(L \ge 8\), elementary integer arithmetic gives \(a \ge 3\), \(2a < L\), and \(8(L - 2a) \ge 2L\). Partition the torus \(\Lambda_L\) into three disjoint families of sites according to the horizontal coordinate \(\bar x_1 \in \{0,\dots,L-1\}\):
\begin{itemize}
  \item \emph{Strip~1}: \(\Sigma_1 := \{x \in \Lambda_L : 0 \le \bar x_1 < a\}\), with horizontal offset \(o(x) = 0\);
  \item \emph{Strip~2}: \(\Sigma_2 := \{x \in \Lambda_L : a \le \bar x_1 < 2a\}\), with horizontal offset \(o(x) = a\);
  \item \emph{Vertical dimers}: for each column \(2a \le \bar x_1 < L\) and each vertical pair index \(0 \le j < L/2\) (using even \(L\)), the two-site vertical dimer
  \[
    \Delta_{x_1, j} := \bigl\{(x_1, 2j),\, (x_1, 2j + 1)\bigr\}.
  \]
\end{itemize}
Let \(\mathcal{P}_L\) be the set of all regions consisting of \(\Sigma_1\), \(\Sigma_2\), and the \(M_d\) vertical dimers, and write \(\mathrm{reg}(x) \in \mathcal{P}_L\) for the unique region containing site \(x\). Let
\begin{equation}\label{eq:fixed-downs}
  F_L := \bigl\{x \in \Lambda_L : 2a \le \bar x_1 < L \text{ and } \bar x_2 \equiv 1 \pmod 2\bigr\}
\end{equation}
be the set of odd-row sites of the vertical dimers. Because \(L\) is even, \(F_L\) contains exactly one site from each dimer, and its cardinality satisfies
\begin{equation}\label{eq:dimer-count}
  M_d := \abs{F_L} = (L - 2a)\,\frac{L}{2} \ge \frac{L^2}{8},
\end{equation}
since \(8 M_d = 4(L - 2a) L \ge L^2\) (in fact \(8(L - 2a) \ge 2L\) implies \(8 M_d = 8(L - 2a)(L/2) \ge 2L(L/2) = L^2\)). Thus \(\abs{\mathcal{P}_L} = M_d + 2\).

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.90cm,y=0.90cm,>=Stealth,line cap=round,line join=round]
\pgfmathsetmacro{\gx}{0.95}
\pgfmathsetmacro{\gy}{1.10}
\pgfmathsetmacro{\gs}{0.65}

\node[anchor=north west,font=\footnotesize\bfseries,inner sep=0pt] at (0.00,6.65) {(a)};

\fill[hubpurplefill,rounded corners=2pt]
  ({\gx-0.24},{\gy-0.24}) rectangle ({\gx+2*\gs+0.24},{\gy+7*\gs+0.24});
\fill[hubpurplefill!65,rounded corners=2pt]
  ({\gx+3*\gs-0.24},{\gy-0.24}) rectangle ({\gx+5*\gs+0.24},{\gy+7*\gs+0.24});

\foreach \ix in {6,7} {
  \foreach \jj in {0,1,2,3} {
    \pgfmathsetmacro{\px}{\gx+\ix*\gs}
    \pgfmathsetmacro{\pya}{\gy+(2*\jj)*\gs}
    \pgfmathsetmacro{\pyb}{\gy+(2*\jj+1)*\gs}
    \fill[hubbluefill,rounded corners=4pt]
      ({\px-0.21},{\pya-0.20}) rectangle ({\px+0.21},{\pyb+0.20});
    \draw[hubblue,line width=0.7pt,rounded corners=4pt]
      ({\px-0.21},{\pya-0.20}) rectangle ({\px+0.21},{\pyb+0.20});
  }
}

\foreach \k in {0,...,7} {
  \draw[midgray!45,densely dotted,line width=0.45pt]
    ({\gx-0.34},{\gy+\k*\gs}) -- ({\gx},{\gy+\k*\gs})
    ({\gx+7*\gs},{\gy+\k*\gs}) -- ({\gx+7*\gs+0.34},{\gy+\k*\gs})
    ({\gx+\k*\gs},{\gy-0.30}) -- ({\gx+\k*\gs},{\gy})
    ({\gx+\k*\gs},{\gy+7*\gs}) -- ({\gx+\k*\gs},{\gy+7*\gs+0.30});
}

\foreach \k in {0,...,7} {
  \draw[midgray!55,line width=0.45pt]
    ({\gx},{\gy+\k*\gs}) -- ({\gx+7*\gs},{\gy+\k*\gs})
    ({\gx+\k*\gs},{\gy}) -- ({\gx+\k*\gs},{\gy+7*\gs});
}

\draw[hubpurple,densely dashed,line width=0.9pt]
  ({\gx},{\gy-0.22}) -- ({\gx},{\gy+7*\gs+0.22})
  ({\gx+3*\gs},{\gy-0.22}) -- ({\gx+3*\gs},{\gy+7*\gs+0.22});

\foreach \ix in {0,...,7} {
  \foreach \iy in {0,...,7} {
    \pgfmathsetmacro{\px}{\gx+\ix*\gs}
    \pgfmathsetmacro{\py}{\gy+\iy*\gs}
    \ifnum\ix<6
      \ifnum\ix=0
        \draw[hubpurple,fill=white,line width=0.75pt] (\px,\py) circle (2.1pt);
      \else
        \ifnum\ix=3
          \draw[hubpurple,fill=white,line width=0.75pt] (\px,\py) circle (2.1pt);
        \else
          \fill[hubpurple] (\px,\py) circle (1.7pt);
        \fi
      \fi
    \else
      \pgfmathtruncatemacro{\isodd}{mod(\iy,2)}
      \ifnum\isodd=1
        \fill[huborange] (\px,\py) circle (2.4pt);
      \else
        \draw[hubblue,fill=white,line width=0.8pt] (\px,\py) circle (2.2pt);
      \fi
    \fi
  }
}

\foreach \ix in {0,...,7} {
  \node[font=\fontsize{6.2pt}{7pt}\selectfont,text=subgray] at ({\gx+\ix*\gs},{\gy-0.50}) {\(\ix\)};
}
\node[font=\fontsize{6.2pt}{7.2pt}\selectfont,text=hubpurple,align=center]
  at ({\gx+1*\gs},{\gy+7*\gs+0.68}) {\textbf{Strip 1}\\(\(a=3\))};
\node[font=\fontsize{6.2pt}{7.2pt}\selectfont,text=hubpurple,align=center]
  at ({\gx+4*\gs},{\gy+7*\gs+0.68}) {\textbf{Strip 2}\\(\(a=3\))};
\node[font=\fontsize{6.2pt}{7.2pt}\selectfont,text=hubblue,align=center]
  at ({\gx+6.5*\gs},{\gy+7*\gs+0.68}) {\textbf{Dimers}\\(\(M_d=8\))};

\draw[hubpurple,fill=white,line width=0.75pt] (0.75,0.18) circle (2.1pt);
\node[anchor=west,font=\fontsize{6.1pt}{7pt}\selectfont] at (0.95,0.18) {Nodal column (\(s=0\))};
\fill[huborange] (0.75,-0.16) circle (2.3pt);
\node[anchor=west,font=\fontsize{6.1pt}{7pt}\selectfont] at (0.95,-0.16) {Fixed \(\downarrow\) on odd row (\(F_L\))};

\node[anchor=north west,font=\footnotesize\bfseries,inner sep=0pt] at (7.00,6.65) {(b)};

\node[anchor=west,font=\scriptsize\bfseries,text=hubblue] at (7.60,6.48) {Vertical dimer (\(D=0 \leftrightarrow D=1\), fixed \(\downarrow\) on odd site)};

\begin{scope}[shift={(8.65,4.65)}]
  \fill[hubbluefill,rounded corners=5pt] (-0.42,-0.32) rectangle (0.42,1.12);
  \draw[hubblue,line width=0.8pt,rounded corners=5pt] (-0.42,-0.32) rectangle (0.42,1.12);
  \draw[midgray!70,line width=0.7pt] (0,0) -- (0,0.80);
  \fill[white] (0,0) circle (5.5pt);
  \draw[hubblue,line width=0.85pt] (0,0) circle (5.5pt);
  \draw[hubblue,line width=0.95pt,->] (0,-0.12) -- (0,0.13);
  \fill[huborangefill] (0,0.80) circle (5.5pt);
  \draw[huborange,line width=0.85pt] (0,0.80) circle (5.5pt);
  \draw[huborange,line width=0.95pt,->] (0,0.92) -- (0,0.67);
  \node[anchor=east,font=\fontsize{6.0pt}{6.8pt}\selectfont,text=subgray] at (-0.50,0.80) {\(2j{+}1\)};
  \node[anchor=east,font=\fontsize{6.0pt}{6.8pt}\selectfont,text=subgray] at (-0.50,0.00) {\(2j\)};
  \node[anchor=north,font=\fontsize{6.2pt}{7.5pt}\selectfont,align=center] at (0,-0.44)
    {\(|\uparrow,\downarrow\rangle\)\\\(D=0,\ \text{amp. } +1\)};
\end{scope}

\draw[black,<->,line width=0.95pt] (9.35,5.05) -- (11.00,5.05);
\node[above=2pt,font=\fontsize{6.3pt}{7pt}\selectfont] at (10.18,5.05) {\(\uparrow\) hop (\(+1\))};
\node[below=2pt,font=\fontsize{6.0pt}{6.8pt}\selectfont,text=subgray] at (10.18,5.05) {\(\downarrow\) fixed};

\begin{scope}[shift={(11.70,4.65)}]
  \fill[hubbluefill,rounded corners=5pt] (-0.42,-0.32) rectangle (0.42,1.12);
  \draw[hubblue,line width=0.8pt,rounded corners=5pt] (-0.42,-0.32) rectangle (0.42,1.12);
  \draw[midgray!70,line width=0.7pt] (0,0) -- (0,0.80);
  \fill[white] (0,0) circle (5.5pt);
  \draw[hubblue,densely dashed,line width=0.85pt] (0,0) circle (5.5pt);
  \node[font=\fontsize{6.0pt}{6.5pt}\selectfont,text=hubblue] at (0,0) {\(0\)};
  \fill[huborangefill] (0,0.80) circle (5.5pt);
  \draw[huborange,line width=0.85pt] (0,0.80) circle (5.5pt);
  \draw[hubblue,line width=0.85pt,->] (-0.07,0.68) -- (-0.07,0.92);
  \draw[huborange,line width=0.85pt,->] (0.07,0.92) -- (0.07,0.68);
  \node[anchor=north,font=\fontsize{6.2pt}{7.5pt}\selectfont,align=center] at (0,-0.44)
    {\(|0,\uparrow\downarrow\rangle\)\\\(D=1,\ \text{amp. } -r\)};
\end{scope}

\node[anchor=west,font=\fontsize{6.5pt}{8.4pt}\selectfont,align=left] at (12.40,5.05)
  {\(\begin{pmatrix}0&1\\1&u\end{pmatrix}\!\binom{1}{-r} = -r\binom{1}{-r}\)\\[4pt]
   \(r = \dfrac{\sqrt{u^2+4}-u}{2} \ge \dfrac{1}{1+u}\)};

\draw[midgray!35,line width=0.5pt] (7.55,3.22) -- (16.25,3.22);

\node[anchor=west,font=\scriptsize\bfseries,text=hubpurple] at (7.60,2.86) {Strip vacancy orbital \(\phi(s) = \sin(\pi s / a)\) (illustrated for \(a = 3\))};

\draw[black,line width=0.6pt] (7.90,0.80) -- (12.55,0.80);
\draw[black,line width=0.6pt] (8.05,0.72) -- (8.05,2.30);

\draw[hubpurple,line width=1.15pt,domain=0:3,samples=60]
  plot ({8.05+1.40*\x},{0.80+1.25*sin(deg(3.14159265*\x/3))});

\draw[hubpurple,fill=white,line width=0.8pt] (8.05,0.80) circle (2.3pt);
\fill[hubpurple] (9.45,{0.80+1.25*0.8660}) circle (2.4pt);
\fill[hubpurple] (10.85,{0.80+1.25*0.8660}) circle (2.4pt);
\draw[midgray,fill=white,densely dashed,line width=0.7pt] (12.25,0.80) circle (2.2pt);

\draw[hubpurple!55,densely dotted,line width=0.55pt]
  (9.45,0.80) -- (9.45,{0.80+1.25*0.8660})
  (10.85,0.80) -- (10.85,{0.80+1.25*0.8660});

\node[below=3pt,font=\scriptsize] at (8.05,0.76) {\(s=0\) (node)};
\node[below=3pt,font=\scriptsize] at (9.45,0.76) {\(1\)};
\node[below=3pt,font=\scriptsize] at (10.85,0.76) {\(2\)};
\node[below=3pt,font=\scriptsize,text=subgray] at (12.25,0.76) {\(a\) (wall)};

\node[anchor=west,font=\fontsize{6.4pt}{8.4pt}\selectfont,align=left,text=hubpurple] at (12.80,1.62)
  {\(\epsilon_{\mathrm{strip}} = -2 - 2\cos(\pi/a)\)\\[3pt]
   \(2\epsilon_{\mathrm{strip}} + 8 \le 12\wL\)};
\end{tikzpicture}
\caption{Geometric structure of the two-strip and vertical-dimer variational state \(\psi_{L,r}\) for even \(L \ge 8\). (a)~Partition of the \(8 \times 8\) periodic torus (\(a = \lfloor 8/4 \rfloor + 1 = 3\)) into Strip~1 (columns \(0,1,2\)), Strip~2 (columns \(3,4,5\)), and \(M_d = (8-6)\cdot 4 = 8\) disjoint vertical dimers in columns \(6,7\). Open purple circles mark the nodal columns \(x_1 = 0, 3\) where the strip vacancy orbital vanishes, filled orange circles mark the fixed down-spin sites \(F_L\) on the odd rows of the dimers, and open blue circles mark the even-row dimer sites. (b)~Top: compression of \(H_{L,u}\) onto the two-state fixed-down-spin subspace of each vertical dimer (down electron fixed on row \(2j+1\)), giving local eigenvalue \(-r \le -1/(1+u)\). Bottom: sine-mode up-vacancy orbital \(\sin(\pi s/a)\) on strip sites \(0 \le s < a\), with node at \(s = 0\) and virtual Dirichlet wall at \(s = a\); inter-region and down-spin hops exit the trial support \(\mathcal{T}_L\) because \(B(c) = F_L\) is fixed and each region carries exactly one up vacancy.}
\label{fig:trial}
\end{figure}

Define the trial support predicate \(\mathcal{T}_L \subseteq \cC_L\) by requiring that the down-spin set be frozen at \(F_L\) and that \(A(c)\) contain exactly one site from each region in \(\mathcal{P}_L\):
\begin{equation}\label{eq:trial-support}
  c \in \mathcal{T}_L \iff B(c) = F_L,\quad \abs{A(c)} = M_d + 2,\quad \text{and}\quad \mathrm{reg}\bigl(A(c)\bigr) = \mathcal{P}_L.
\end{equation}
For every \(c \in \mathcal{T}_L\), we have \(\abs{A(c)} = \abs{B(c)} + 2\), so \(c \in \cC_{L,v}\) lies in the two-hole sector, and the map \(x \mapsto \mathrm{reg}(x)\) is injective on \(A(c)\).

For any real parameter \(r \in \R\), define the single-site orbital amplitude
\begin{equation}\label{eq:trial-amp}
  \phi_r(x) :=
  \begin{cases}
    \sin\bigl(\theta\,(\bar x_1 - o(x))\bigr), & x \in \Sigma_1 \cup \Sigma_2,\\
    1, & x \in F_L,\\
    -r, & x \notin \Sigma_1 \cup \Sigma_2 \cup F_L,
  \end{cases}
\end{equation}
and define the product trial state \(\psi_{L,r} \in \cH_{L,v}\) by
\begin{equation}\label{eq:trial-state}
  \psi_{L,r}(c) :=
  \begin{cases}
    \displaystyle \prod_{x \in A(c)} \phi_r(x), & c \in \mathcal{T}_L,\\
    0, & c \notin \mathcal{T}_L.
  \end{cases}
\end{equation}
On the reference configuration \(c_{\mathrm{ref}}\) with \(B(c_{\mathrm{ref}}) = F_L\) and \(A(c_{\mathrm{ref}}) = \{(1,0), (a+1, 0)\} \cup F_L\), we have \(c_{\mathrm{ref}} \in \mathcal{T}_L\) and \(\psi_{L,r}(c_{\mathrm{ref}}) = \sin(\theta)^2 > 0\) (since \(a \ge 3\) implies \(0 < \theta \le \pi/3\)), so \(\psi_{L,r}\) is nonzero for every \(r \in \R\).

\subsection{Exact fermionic signs and support-restricted eigenvalue identity}\label{subsec:trial-action}

A central feature of the vertical-column partition \(\mathcal{P}_L\) is that every region is an interval (or union of consecutive columns) with respect to the site rank \(\rho(x) = \bar x_1 L + \bar x_2\), which determines the exact Jordan--Wigner hopping signs inside every region.

\begin{lemma}[Intra-region hopping signs]\label{lem:trial-signs}
Let \(L \ge 8\) be even, let \(c \in \mathcal{T}_L\), and suppose \(M_\uparrow(x, y; c)\) holds with \(\mathrm{reg}(y) = \mathrm{reg}(x)\). Then
\begin{equation}\label{eq:trial-polarity}
  \alpha_\uparrow(x, y; c) =
  \begin{cases}
    -1, & x \in \Sigma_1 \cup \Sigma_2,\\
    +1, & x \notin \Sigma_1 \cup \Sigma_2.
  \end{cases}
\end{equation}
\end{lemma}

\begin{proof}
Suppose first that \(\rho(x) < \rho(y)\). Because \(\rho(z) = \bar z_1 L + \bar z_2\) is lexicographic in \((\bar z_1, \bar z_2)\) and \(\mathrm{reg}(x) = \mathrm{reg}(y)\), any intermediate site \(z\) with \(\rho(x) < \rho(z) < \rho(y)\) lies in the same region \(\mathrm{reg}(z) = \mathrm{reg}(x)\): for a strip, \(o(x) \le \bar x_1 \le \bar z_1 \le \bar y_1 < o(x) + a\); for a vertical dimer \(\Delta_{x_1, j}\), we must have \(\bar x_2 = 2j\) and \(\bar y_2 = 2j + 1\), so no intermediate site exists at all. In either case, since \(x \in A(c)\) is the unique up vacancy in \(\mathrm{reg}(x)\), we have \(z \notin A(c)\) and \(z \notin B(c) = F_L\) for every strictly intermediate site \(z\), so \(p_c(z) = +1\). Consequently, \(\Lambda_c(x)\,\Lambda_c(y) = p_c(x)\).

By Lemma~\ref{lem:string-parity},~\eqref{eq:jw-factor} and~\eqref{eq:coeff-factor} give
\[
  \alpha_\uparrow(x, y; c) = -(-1)^{\1_{x \in B(c)} + \1_{y \in B(c)}}\,\Lambda_c(x)\,\Lambda_c(y)\,\sigma_{\mathrm{or}}(y, x).
\]
Here \(\sigma_{\mathrm{or}}(y, x) = -1\) (since \(\rho(x) < \rho(y)\)), and \(x \in A(c)\).
\begin{itemize}
  \item If \(x \in \Sigma_1 \cup \Sigma_2\), then \(x, y \notin F_L = B(c)\), so \(p_c(x) = -1\), and \(\alpha_\uparrow(x, y; c) = -(+1)(-1)(-1) = -1\).
  \item If \(x \notin \Sigma_1 \cup \Sigma_2\), then \((x, y) = ((x_1, 2j), (x_1, 2j+1))\), so \(x \notin B(c)\) and \(y \in B(c)\), giving \(p_c(x) = -1\) and \((-1)^{\1_{x \in B(c)} + \1_{y \in B(c)}} = -1\); hence \(\alpha_\uparrow(x, y; c) = -(-1)(-1)(-1) = +1\).
\end{itemize}
When \(\rho(y) < \rho(x)\), swapping the roles of \(x\) and \(y\) gives \(\Lambda_c(y)\,\Lambda_c(x) = p_c(y)\) with \(y \notin A(c)\) and \(\sigma_{\mathrm{or}}(y, x) = +1\). On a strip, \(y \notin B(c)\) gives \(p_c(y) = +1\) and \(\alpha_\uparrow = -(+1)(+1)(+1) = -1\); on a dimer, \(x \in B(c)\) and \(y \notin B(c)\) give \(p_c(y) = +1\) and \(\alpha_\uparrow = -(-1)(+1)(+1) = +1\).
\end{proof}

\begin{lemma}[Support-restricted Hamiltonian action]\label{lem:trial-eigen}
Let \(L \ge 8\) be even, let \(v \ge 0\), and choose \(r \in \R\) solving \((v + r) r = 1\). Set \(\epsilon_{\mathrm{strip}}(L) := -(2 + 2\cos\theta)\). Then at every configuration \(c \in \cC_L\) with \(\psi_{L,r}(c) \ne 0\),
\begin{equation}\label{eq:restricted-eigen}
  (H_{L,v} \psi_{L,r})(c) = \bigl(2\epsilon_{\mathrm{strip}}(L) - r M_d\bigr)\,\psi_{L,r}(c).
\end{equation}
Consequently,
\begin{equation}\label{eq:trial-rayleigh}
  \ip{\psi_{L,r}}{H_{L,v} \psi_{L,r}}_{\R} = \bigl(2\epsilon_{\mathrm{strip}}(L) - r M_d\bigr)\norm{\psi_{L,r}}^2.
\end{equation}
\end{lemma}

\begin{proof}
Fix \(c\) with \(\psi_{L,r}(c) \ne 0\); then \(c \in \mathcal{T}_L\) and \(\phi_r(x) \ne 0\) for all \(x \in A(c)\). Examine every term in~\eqref{eq:T-edges} evaluated at \(c\), writing \(h \in \mathcal{N}_L\) for nearest-neighbor shifts:
\begin{enumerate}
  \item Every down-spin hop \(M_\downarrow(x, x+h; c)\) changes \(B(c) = F_L\) and therefore exits \(\mathcal{T}_L\), contributing \(0\).
  \item An up-vacancy hop \(M_\uparrow(x, x+h; c)\) requires \(x \in A(c)\). The destination \(J_\uparrow(x, x+h; c)\) remains in \(\mathcal{T}_L\) if and only if \(\mathrm{reg}(x + h) = \mathrm{reg}(x)\), because moving the unique vacancy of \(\mathrm{reg}(x)\) into another region leaves \(\mathrm{reg}(x)\) empty of vacancies.
\end{enumerate}
When \(\mathrm{reg}(x + h) = \mathrm{reg}(x)\) for \(x \in A(c)\), necessarily \(x + h \notin A(c)\) (by injectivity of \(\mathrm{reg}\) on \(A(c)\)), so \(M_\uparrow(x, x+h; c)\) holds automatically, and the product~\eqref{eq:trial-state} replaces \(\phi_r(x)\) by \(\phi_r(x + h)\). Writing \(s(x) := \bar x_1 - o(x)\) on strips and applying Lemma~\ref{lem:trial-signs}:
\begin{itemize}
  \item \emph{Strip sites (\(x \in \Sigma_1 \cup \Sigma_2\)).} Since \(\phi_r(x) = \sin(\theta s(x)) \ne 0\), we have \(1 \le s(x) \le a - 1\). The left neighbor \(x - e_1\) always stays in the same strip with amplitude \(\sin(\theta(s(x) - 1))\); the right neighbor \(x + e_1\) stays in the strip with amplitude \(\sin(\theta(s(x) + 1))\) when \(s(x) < a - 1\), and exits the strip when \(s(x) = a - 1\), matching \(\sin(\theta a) = \sin\pi = 0\). The two vertical neighbors \(x \pm e_2\) stay in the same strip with amplitude \(\phi_r(x)\). Multiplying by the strip sign \(-1\) gives
  \[
    -\bigl(\sin(\theta(s(x)+1)) + \sin(\theta(s(x)-1)) + 2\sin(\theta s(x))\bigr) = -(2 + 2\cos\theta)\,\phi_r(x) = \epsilon_{\mathrm{strip}}(L)\,\phi_r(x).
  \]
  \item \emph{Dimer sites (\(x \notin \Sigma_1 \cup \Sigma_2\)).} Because \(L\) is even, the unique neighbor \(x + h\) in the same dimer \(\mathrm{reg}(x)\) is the vertical partner \(y = x + e_2\) (if \(\bar x_2\) is even) or \(y = x - e_2\) (if \(\bar x_2\) is odd), with sign \(+1\). If \(x \in F_L\) (odd row, \(\phi_r(x) = 1\)), the hopping contribution is \(\phi_r(y) = -r = (-(v+r) + v)\phi_r(x)\). If \(x \notin F_L\) (even row, \(\phi_r(x) = -r\)), the hopping contribution is \(\phi_r(y) = 1 = (v + r) r = -(v + r)\phi_r(x)\), using \((v + r) r = 1\).
\end{itemize}
Combining both cases, for every \(x \in A(c)\), the local hopping sum at \(x\) equals \((\varepsilon_{\mathrm{reg}}(\mathrm{reg}(x)) + v\,\1_{x \in F_L})\,\psi_{L,r}(c)\), where \(\varepsilon_{\mathrm{reg}}\) equals \(\epsilon_{\mathrm{strip}}(L)\) on \(\Sigma_1, \Sigma_2\) and \(-(v + r)\) on each dimer. Summing over \(x \in A(c)\) (which visits each of the \(M_d + 2\) regions once) gives
\[
  (T_L \psi_{L,r})(c) = \bigl(2\epsilon_{\mathrm{strip}}(L) - (v + r) M_d + v\,\abs{A(c) \cap F_L}\bigr)\,\psi_{L,r}(c).
\]
Finally, since \(B(c) = F_L\), we have \(D(c) + \abs{A(c) \cap F_L} = \abs{F_L} = M_d\). Adding the on-site repulsion term \(v D(c)\,\psi_{L,r}(c)\) cancels \(v\,\abs{A(c) \cap F_L}\) against \(-v M_d\) identically, proving~\eqref{eq:restricted-eigen}. Multiplying~\eqref{eq:restricted-eigen} by \(\overline{\psi_{L,r}(c)}\) and summing over all \(c \in \cC_L\) yields~\eqref{eq:trial-rayleigh}.
\end{proof}

\subsection{Finite-repulsion energy bound across all even sizes}\label{subsec:energy-bounds}

We now collect the exact ferromagnetic value, global lower bound, and both competing variational upper bounds across all even \(L \ge 4\) and all \(u \in [0,\infty]\).

\begin{theorem}[Competing variational bounds and energy envelope]\label{thm:energy-bounds}
For every even integer \(L \ge 4\) and every repulsion \(u \in [0,\infty]\):
\begin{align}
  E_F(L,u) + 8 &= \wL,\label{eq:eb-ferro}\\
  -256\,\Xlu &\le E_0(L,u) + 8,\label{eq:eb-lower}\\
  E_0(L,u) + 8 &\le \Bigl(1 - \frac{1}{128}\Bigr)\wL,\label{eq:eb-spiral}\\
  E_0(L,u) + 8 &\le 12\,\wL - \frac{1}{8}\,\Xlu.\label{eq:eb-dimer}
\end{align}
\end{theorem}

\begin{proof}
Equations~\eqref{eq:eb-ferro},~\eqref{eq:eb-lower}, and~\eqref{eq:eb-spiral} were already proved in Proposition~\ref{prop:projected-bounds}(1)--(2) and Corollary~\ref{cor:envelope}(1). It remains to prove~\eqref{eq:eb-dimer}.

If \(u = \infty\), then \(\Xlu = 0\) and~\eqref{eq:eb-dimer} follows immediately from~\eqref{eq:eb-spiral} since \(\wL \ge 0\). Assume therefore that \(u = v \in [0,\infty)\).

\emph{Case 1: even \(L \ge 8\).} Take the positive root
\[
  r := \frac{\sqrt{v^2 + 4} - v}{2}.
\]
Direct algebra gives \((v + r) r = 1\) and \(0 < r \le 1\) (since \(v \ge 0\) implies \(r^2 \le r^2 + v r = 1\)); hence \((1 + v) r = r + v r \ge r^2 + v r = 1\), so
\begin{equation}\label{eq:root-lower}
  r \ge \frac{1}{1 + v}.
\end{equation}
Because \(\psi_{L,r} \in \cH_{L,v}\) is nonzero, the Rayleigh--Ritz principle and Lemma~\ref{lem:trial-eigen} yield
\[
  E_0(L,v) + 8 \le \bigl(2\epsilon_{\mathrm{strip}}(L) + 8\bigr) - r M_d.
\]
By~\eqref{eq:dimer-count} and~\eqref{eq:root-lower}, \(r M_d \ge \frac{1}{1+v}\cdot\frac{L^2}{8} = \frac{1}{8} X_{L,v}\). For the strip kinetic cost, write \(t_0 := \pi/L\). Since \(L \ge 8\) and \(\pi < 4\), we have \(0 < t_0 \le 1\), and from \(L \le 4a\) (as \(a = \lfloor L/4\rfloor + 1\)) we have \(0 < \theta = \pi/a \le 4 t_0\). Using the elementary inequalities \(1 - \cos\theta \le \theta^2/2\) and \(\sin t_0 \ge t_0 - t_0^3/6 \ge (5/6) t_0\) (for \(0 \le t_0 \le 1\)), we obtain
\[
  2\epsilon_{\mathrm{strip}}(L) + 8 = 4(1 - \cos\theta) \le 2\theta^2 \le 32 t_0^2 \le 32 \cdot \frac{36}{25} \sin^2 t_0 = \frac{288}{25}\,\wL \le 12\,\wL,
\]
establishing~\eqref{eq:eb-dimer} for all even \(L \ge 8\).

\emph{Case 2: \(L \in \{4, 6\}\).} Because \(L \le 6\), we have \(X_{L,v} = L^2 / (1 + v) \le L^2 \le 36\), while the elementary bound \(\sin(\pi/L) \ge 2/L\) gives \(\wL L^2 \ge 16\), hence \(36 \le (36/16)\cdot 36\,\wL = 81\,\wL\), i.e., \(X_{L,v} \le 81\,\wL\). Therefore
\[
  \Bigl(1 - \frac{1}{128}\Bigr)\wL < \frac{15}{8}\,\wL = 12\,\wL - \frac{81}{8}\,\wL \le 12\,\wL - \frac{1}{8}\,X_{L,v},
\]
so~\eqref{eq:eb-spiral} already implies~\eqref{eq:eb-dimer}.
\end{proof}

\section{Uniform Gap and Macroscopic Spin Reduction}\label{sec:assembly}

\subsection{Single convex combination across all repulsions}\label{subsec:convex}

The upper bounds~\eqref{eq:eb-spiral} and~\eqref{eq:eb-dimer} dominate opposite sides of the two-scale crossover \(1 + u \asymp L^4\). A single repulsion-independent convex combination of these two inequalities leaves a positive margin of at least \(\Dstar(L,u) = (\wL + \Xlu)/32768\) below the high-spin lower bound~\eqref{eq:sector-floor} everywhere on \(u \in [0,\infty]\).

\begin{lemma}[Uniform margin]\label{lem:margin}
For every even integer \(L \ge 4\) and every repulsion \(u \in [0,\infty]\),
\begin{equation}\label{eq:margin}
  E_0(L,u) + \Dstar(L,u) + 8 \le \Bigl(1 - \frac{1}{256}\Bigr)\wL - 512\,\delta\,\Xlu,
\end{equation}
where \(\delta = 10^{-120}\) and \(\Dstar(L,u) = (\wL + \Xlu)/32768 > 0\).
\end{lemma}

\begin{proof}
Since \(L \ge 4\), \(\wL = 4\sin^2(\pi/L) > 0\) and \(\Xlu \ge 0\), so \(\Dstar(L,u) > 0\). Taking \(\frac{3999}{4000}\) times~\eqref{eq:eb-spiral} plus \(\frac{1}{4000}\) times~\eqref{eq:eb-dimer} from Theorem~\ref{thm:energy-bounds} gives
\[
  E_0(L,u) + 8
  \le \Bigl(\frac{3999}{4000}\cdot\frac{127}{128} + \frac{12}{4000}\Bigr)\wL - \frac{1}{32000}\,\Xlu
  = \frac{509409}{512000}\,\wL - \frac{1}{32000}\,\Xlu.
\]
Subtracting this from the right-hand side of~\eqref{eq:margin}, noting that \(1 - 1/256 = 510000/512000\), yields a residual gap of
\[
  \frac{591}{512000}\,\wL + \Bigl(\frac{1}{32000} - 512\cdot 10^{-120}\Bigr)\Xlu.
\]
Since \(\frac{591}{512000} > \frac{1}{32768}\) (as \(591 \cdot 32768 = 19{,}365{,}888 > 512{,}000\)) and \(\frac{1}{32000} - \frac{1}{32768} = \frac{3}{4{,}096{,}000} > 512\cdot 10^{-120}\), both coefficients exceed \(1/32768\), proving~\eqref{eq:margin}.
\end{proof}

\subsection{Proof of the main theorems}\label{subsec:main-proofs}

\begin{proof}[Proof of Theorem~\ref{thm:exclusion}]
Let \(L \ge 4\) be even, \(u \in [0,\infty]\), and \(f \in \cH_{L,u}\).

\emph{Part (1), fixed down-spin count.} Suppose \(f \in \cW_m\) with \(m \le \delta L^2\). If \(u = \infty\), then \(\Xlu = 0\); multiplying~\eqref{eq:margin} by \(\norm{f}^2 \ge 0\) and combining with Proposition~\ref{prop:projected-bounds}(3) yields
\[
  \bigl(E_0(L,\infty) + \Dstar(L,\infty)\bigr)\norm{f}^2 \le \Bigl(\Bigl(1 - \frac{1}{256}\Bigr)\wL - 8\Bigr)\norm{f}^2 \le \ip{f}{H_{L,\infty} f}_{\R}.
\]
If \(u = v \in [0,\infty)\), then \(512 m / (1 + v) \le 512 \delta L^2 / (1 + v) = 512 \delta X_{L,v}\). Combining~\eqref{eq:margin} (multiplied by \(\norm{f}^2\)) with Theorem~\ref{thm:finite-repulsion}(2) gives
\[
  \bigl(E_0(L,v) + \Dstar(L,v)\bigr)\norm{f}^2
  \le \Bigl(\Bigl(1 - \frac{1}{256}\Bigr)\wL - \frac{512 m}{1 + v} - 8\Bigr)\norm{f}^2
  \le \ip{f}{H_{L,v} f}_{\R}.
\]

\emph{Part (1), definite total spin.} Suppose \(\mathbf{S}^2 f = S(S+1) f\) with \(\Smax - S \le \delta L^2\). Combining Corollary~\ref{cor:envelope}(2) and Lemma~\ref{lem:margin} gives
\begin{equation}\label{eq:sector-gap-derived}
  E_0(L,u) + \Dstar(L,u) \le E(L,u; S).
\end{equation}
Since \(f \in \cH_{L,u}\) satisfies \(\mathbf{S}^2 f = S(S+1) f\), homogeneity of the Rayleigh quotient yields \(E(L,u; S)\norm{f}^2 \le \ip{f}{H_{L,u} f}_{\R}\) (trivially if \(f = 0\), and by normalization into \(\cS_{L,u}(S)\) if \(f \ne 0\)). Combining this with~\eqref{eq:sector-gap-derived} proves~\eqref{eq:form-exclusion}.

\emph{Part (2), ground eigenstates.} Let \(f \in \cH_{L,u}\) be nonzero with \(H_{L,u} f = E_0(L,u) f\). Then \(\norm{f}^2 > 0\), \(\Dstar(L,u)\norm{f}^2 > 0\), and \(\ip{f}{H_{L,u} f}_{\R} = E_0(L,u)\norm{f}^2\). If \(\mathbf{S}^2 f = S(S+1) f\) with \(\Smax - S \le \delta L^2\), or if \(f \in \cW_m\) with \(m \le \delta L^2\), part (1) would imply \((E_0(L,u) + \Dstar(L,u))\norm{f}^2 \le E_0(L,u)\norm{f}^2\), contradicting \(\Dstar(L,u)\norm{f}^2 > 0\). Hence \(\Smax - S > 10^{-120} L^2\) and \(m > 10^{-120} L^2\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Part (1) is~\eqref{eq:eb-ferro}. For part (2), positivity \(\Dstar(L,u) > 0\) holds by Lemma~\ref{lem:margin}; setting \(S = \Smax\) in~\eqref{eq:sector-gap-derived} gives \(\Dstar(L,u) \le E_F(L,u) - E_0(L,u)\), while subtracting~\eqref{eq:eb-lower} from~\eqref{eq:eb-ferro} yields \(E_F(L,u) - E_0(L,u) \le \wL + 256\,\Xlu\). Part (3) is~\eqref{eq:sector-gap-derived}. For part (4), existence of a nonnegative minimizing spin sector \(S \ge 0\) with \(\cS_{L,u}(S) \ne \varnothing\) and \(E(L,u; S) = E_0(L,u)\) is Proposition~\ref{prop:finite-spectrum}(4). Finally, if any real \(S \in \R\) satisfies \(E(L,u; S) = E_0(L,u)\), then \(\Smax - S \le \delta L^2\) would contradict \(0 < \Dstar(L,u) \le E(L,u; S) - E_0(L,u) = 0\) from~\eqref{eq:sector-gap-derived}; hence \(\Smax - S > 10^{-120} L^2\).
\end{proof}

\begin{remark}[Domain conventions and scaling sequences]\label{rem:edge-cases}
Three immediate consequences of Theorems~\ref{thm:main} and~\ref{thm:exclusion} clarify the quantification over real \(S\) and over arbitrary sequences \((L, u_L)\):
\begin{enumerate}
  \item \emph{No spurious solutions from empty sectors or negative roots.} By~\eqref{eq:eb-spiral} and \(\wL \le 4\), \(E_0(L,u) < -4 < 0\), so empty spin sectors (whose real infimum is \(0\)) never attain \(E_0(L,u)\). Likewise, if \(S_0 \ge 0\) is a physical spin, the second root \(S = -S_0 - 1 < 0\) of \(S(S+1) = S_0(S_0+1)\) never enters the hypothesis \(\Smax - S \le \delta L^2\) (which forces \(S > 0\) for \(L \ge 4\)) and trivially satisfies \(\Smax - S > \Smax > \delta L^2\).
  \item \emph{Arbitrary sequences of sizes and repulsions.} Because every bound in Theorem~\ref{thm:main} holds at each finite \((L,u)\) without exchanging limits, for any sequence of even sizes \(L_k \to \infty\) and any sequence of repulsions \(u_k \in [0,\infty]\) (fixed \(u\), scaling \(1 + u_k \asymp L_k^4\), or \(u_k = \infty\)), the uniform inequality \(16 \le \wL L^2 \le 64\) yields
  \[
    \frac{16 L_k^{-2} + X_{L_k, u_k}}{32768} \le E_F(L_k, u_k) - E_0(L_k, u_k) \le 64 L_k^{-2} + 256 X_{L_k, u_k},
  \]
  while every sequence of minimizing spin multiplets \(S_k\) satisfies \(\liminf_{k \to \infty} (\Smax(L_k) - S_k)/L_k^2 \ge 10^{-120}\).
\end{enumerate}
\end{remark}

\section{Discussion}\label{sec:discussion}

Theorems~\ref{thm:main} and~\ref{thm:exclusion} establish a uniform quantitative description of two-hole magnetism in the square-lattice repulsive Hubbard model across all repulsions \(0 \le U/t \le \infty\) and every even torus \(L \ge 4\). Earlier work by S\"ut\H{o}~\cite{Suto1991} excluded saturated ground states for two holes on even square tori at every repulsion, while at \(U = \infty\) the fixed-hole lower bound \(E_0 \ge -8\)~\cite{Trugman1990} together with the exact polarized energy \(E_F = -8 + \wL\) (Proposition~\ref{prop:projected-bounds}) gives \(0 \le E_F - E_0 \le \wL = O(L^{-2})\), and the companion formalization~\cite{MisakiInfiniteU} proved macroscopic spin reduction only in the projected \(U = \infty\) model for \(L \ge 10^{50}\). By retaining all doubly occupied configurations at finite \(U\) and imposing the projection directly at \(U = \infty\), our proof bridges the entire finite-repulsion half-line to the hard-constraint endpoint without exchanging finite-size and strong-coupling limits.

The variational bounds reflect a clean interplay between two energy scales. For \(1 + U/t \gg L^4\) (including \(U = \infty\)), the corrected spiral wave of Proposition~\ref{prop:projected-bounds} supplies an \(O(L^{-2})\) energy gain over \(E_F\), whereas for \(1 + U/t \ll L^4\) (and extensively as \(\Theta(L^2)\) at fixed finite \(U/t\)) the vertical-dimer construction supplies an \(O(L^2/(1 + U/t))\) gain. In hopping units, the gain per dimer within our restricted trial space is \(r = (\sqrt{u^2 + 4} - u)/2\), approaching \(1\) at weak coupling (covalent dimer bonding) and decaying as \(1/u\) at strong coupling, matching the scale of virtual-doublon superexchange~\cite{Anderson1959,Chao1977,MacDonald1988} with a coefficient fixed by the pinned down spin. The crossover \(1 + U/t \asymp L^4\) compares these two variational energy scales; it neither locates a phase transition nor fixes the spatial spin texture of true ground states. Crucially, the reciprocal-weight edge inequality of Section~\ref{sec:lower} preserves the zero-doublon Pauli lower bound untouched when double occupancies are switched on, paying only \(u D\) plus a controllable \(O(m/(1+u))\) error, so that combining it with the fixed convex combination of the two variational upper bounds yields the uniform separation \(\Dstar = (\wL + X)/32768\) for every state with \(m \le 10^{-120} L^2\) down spins.

This finite-volume uniformity also complements numerical and experimental studies of few-hole Hubbard systems. At \(U = \infty\), finite-cluster calculations mapped the spin and hole-number dependence of the ground-state energy~\cite{Fang1989,Takahashi1982,Riera1989}, and for two holes Ivantsov, Ferraz, and Kochetov~\cite[Fig.~1]{Ivantsov2017} found a single-spin-flip state below the saturated minimum on periodic clusters up to \(12 \times 12\). Kusakabe and Aoki analyzed the crossover from spiral to antiferromagnetic correlations in a strong-coupling scaling framework~\cite{Kusakabe1994} as well as the response to boundary twists at \(U = \infty\)~\cite{Kusakabe1995}, while full configuration interaction quantum Monte Carlo simulations at large finite \(U\) with two or three holes observed local ferromagnetic domains coexisting with low total spin~\cite{Yun2023}. Recent experiments on a four-dot three-electron plaquette~\cite{Dehollain2020} and a particle-doped triangular optical lattice~\cite{Lebrat2024} probe different charge sectors and geometries; our theorem constrains only the global total spin on even periodic square tori with two holes and zero flux, leaving full room for local ferromagnetic correlations around each hole.

Several open questions lie beyond the scope of the present theorems:
\begin{enumerate}
  \item \emph{Singlet ground states and limiting spin density.} While Theorem~\ref{thm:main} proves \(\Smax - S > 10^{-120} L^2\) for every minimizing multiplet across all \(0 \le U/t \le \infty\), it leaves open whether a spin-singlet ground state (\(S = 0\)) always exists for even \(L\) (as seen numerically on small clusters at \(U = \infty\)~\cite{Fang1989} and at large finite \(U\)~\cite{Yun2023}), whether every ground multiplet is a singlet when \(U > 0\) (note that at \(U = 0\) on \(L = 4\), single-particle zero-mode degeneracy already yields both \(S = 0\) and \(S = 2\) ground states at energy \(-24\)), and what value the limiting spin density \(\lim_{L\to\infty} S/L^2\) takes.
  \item \emph{Unconstrained excitation gap.} The quantity \(\Dstar = (\wL + X)/32768\) bounds the energy separation between the specified high-spin sectors (\(\Smax - S \le 10^{-120} L^2\)) and \(E_0\), not the first excitation gap of \(H_{L,u}\) in the full Hilbert space.
  \item \emph{Tighter constants and non-bipartite or twisted geometries.} Sharpening the exclusion fraction \(10^{-120}\) in the projected estimate~\eqref{eq:proj-dilute} would be required to make the bound nontrivial beyond \(m = 0\) on physically accessible sizes \(L \sim 10\)--\(100\). Extending the finite-\(U\) theorem to odd \(L\) with negative hopping \(-t\) (where a site-local staggered sign transformation reversing every nearest-neighbor hop is geometrically impossible around odd cycles) or to twisted boundary conditions (where half a flux quantum can stabilize full polarization on \(4 \times 4\) at \(U = \infty\)~\cite{Kusakabe1995}) also remains open.
  \item \emph{Higher hole counts and positive doping.} Two-hole binding compares ground-state energies across \(N_e = V, V-1, V-2\), whereas our bounds compare spin sectors at fixed \(N_e = V - 2\). At \(U = \infty\), single-spin-flip criteria probe local stability of saturated ferromagnetism for dilute holes~\cite{Barbieri1990} and at finite hole density~\cite{Shastry1990}, while Hanisch, Uhrig, and M\"uller-Hartmann~\cite{Hanisch1997} developed variational spin-flip criteria covering both finite and infinite \(U\). Numerical studies at \(U = \infty\) have further examined spin polarization in coupled chains~\cite{Liang1995} and shell-filling effects on the square lattice~\cite{Becca2001}. Regarding macroscopic phase separation, exact energy bounds at \(U = \infty\) rule out separation between an undoped insulator and a hole-rich phase in two dimensions~\cite{Becca2000}, whereas numerical and semiclassical studies of the two-dimensional \(t\)--\(J\) model indicate an instability toward phase separation as \(J\) increases~\cite{Eisenberg2002}. Determining how ferromagnetic domains scale jointly with hole density, \(L\), and \(U/t\) in the finite-\(U\) Hubbard model remains an open problem.
\end{enumerate}

\appendix
\section{Formal Verification in Lean 4}\label{app:verification}

All eleven formal comparison targets were verified in Lean~4~\cite{Lean4} (version~4.36.0, commit \code{611c117bfaf7b7ae}) using Mathlib~\cite{Mathlib} (version~v4.36.0, commit \code{fc4f59e577feb1a4}) in the standalone Apache-2.0 repository \code{nagaoka-finite-u-lean} (revision \code{5e0c43e}, publicly available at \url{https://github.com/takkyu2/nagaoka-finite-u-lean} and archived on Zenodo at \url{https://doi.org/10.5281/zenodo.25667861}). The formalization uses exclusively Lean's three standard logical axioms (\code{propext}, \code{Classical.choice}, and \code{Quot.sound}), with zero \code{sorry}, zero \code{admit}, zero custom \code{axiom}, zero \code{unsafe}/\code{partial} declarations, and zero \code{native_decide} in the entire proof library. No theorem from the mathematical-physics literature and no floating-point or numerical solver output enters any proof.

\subsection{Repository layout and declaration concordance}\label{subsec:concordance}

The standalone repository comprises 123 tracked files totaling 529,563 bytes (0.51~MiB), including 84 Lean source files all carrying explicit \code{module} headers (longest file: 224 physical lines). The independent specification \code{Challenge.lean} (224 physical lines, 10,499 bytes) imports only three targeted Mathlib modules (\path{Mathlib.Analysis.Complex.Basic}, \path{Mathlib.Analysis.SpecialFunctions.Trigonometric.Basic}, and \path{Mathlib.Data.ZMod.Basic}), defines all 51 named model constants in the \code{Hubbard} namespace, and places one intentional \code{sorry} placeholder at each of the eleven comparison targets listed in \code{comparator.json}. The proof entry point \code{Solution.lean} (122 lines) imports no part of \code{Challenge.lean}; it proves all eleven targets from an independent copy of the 51 model declarations (43 in \code{FiniteU/Model.lean}, 3 in \code{FiniteU/Numbers.lean}, 1 in \code{FiniteU/Highest.lean} and 4 in \code{FiniteU/Gauge.lean}). The proof library combines 30 new modules under \code{FiniteU/} with all 50 projected infinite-\(U\) modules under \code{Nagaoka/}, recompiled verbatim from \code{nagaoka-two-holes-lean}~\cite{MisakiInfiniteU}. Neither \code{Challenge.lean} nor \code{Solution.lean} from that repository is imported.

Table~\ref{tab:concordance} maps all eleven comparator-verified theorems in \code{Challenge.lean} and \code{Solution.lean} (in exact \code{comparator.json} order) to the numbered results in this paper. To keep the main exposition free of implementation identifiers, Table~\ref{tab:module-map} collects the section-by-section correspondence between main-text definitions and proof stages (Sections~\ref{sec:model}--\ref{sec:assembly}) and the underlying Lean modules and internal declarations.

\begin{table}[htbp]
\centering\footnotesize
\caption{Declaration concordance for all eleven comparator-verified targets in \code{Challenge.lean} / \code{Solution.lean} (namespace \code{Hubbard}, in exact \code{comparator.json} order), together with archived transitive declaration counts from \code{scripts/Interface.lean}.}
\label{tab:concordance}
\begin{tabularx}{\linewidth}{@{}r>{\raggedright\arraybackslash}p{3.8cm}>{\raggedright\arraybackslash}p{2.7cm}rr>{\raggedright\arraybackslash}X@{}}
\toprule
\# & Lean target (\code{Hubbard.*}) & Paper result & Total decls & Local decls & Verified content \\
\midrule
1 & \code{canonical_electrons} & Prop.~\ref{prop:car} & 9,636 & 58 & Site count, Fock size \(2^{2L^2}\), four shifts, adjunction, CAR \\
2 & \code{electronic_model} & Prop.~\ref{prop:electronic-model} & 15,827 & 97 & Charge, \(\hat D = D\), physical \(2 S^z\), \(C_\infty H_u C_\infty = H_\infty\) \\
3 & \code{staggered_sign} & Prop.~\ref{prop:staggered} & 16,070 & 141 & Staggered involution \(G_L\) intertwining \(H_{L,u}\) and \(H_{L,u}^-\) \\
4 & \code{spin_symmetry} & Prop.~\ref{prop:spin-sym} & 16,314 & 155 & Self-adjointness of \(H_{L,u}\), \((S^+)^\dagger = S^-\), spin conservation \\
5 & \code{finite_spectrum} & Prop.~\ref{prop:finite-spectrum} & 29,670 & 426 & Attainment of \(E_0\), \(E(L,u;S)\); exact occupied spin sectors \\
6 & \code{highest_weight} & Prop.~\ref{prop:highest-weight} & 16,626 & 192 & Magnetic projection and iterated \(S^+\) highest weight \\
7 & \code{finite_repulsion} & Thm.~\ref{thm:finite-repulsion} & 30,031 & 767 & Finite-\(u\) coarse and dilute quadratic-form lower bounds \\
8 & \code{energy_bounds} & Thm.~\ref{thm:energy-bounds} & 30,347 & 951 & Exact \(E_F\), \(-256 X\) floor, spiral and dimer upper bounds \\
9 & \code{exclusion} & Thm.~\ref{thm:exclusion}(1) & 30,925 & 1,343 & Quadratic-form separation for high spin and small \(m\) \\
10 & \code{ground_vectors} & Thm.~\ref{thm:exclusion}(2) & 30,929 & 1,347 & Strict drop \(> 10^{-120} L^2\) for ground eigenstates of definite spin or weight \\
11 & \code{macroscopic_spin_drop} & Thm.~\ref{thm:main} & 30,944 & 1,362 & Unified all-\(u\), all-even-\(L \ge 4\) energy and spin-drop theorem \\
\bottomrule
\end{tabularx}
\end{table}

\begin{table}[htbp]
\centering\footnotesize
\caption{Section-by-section mapping between main-text definitions and proof stages (Sections~\ref{sec:model}--\ref{sec:assembly}) and the Lean modules and internal declarations in \code{nagaoka-finite-u-lean}.}
\label{tab:module-map}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{4.3cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Section & Mathematical component & Lean modules and declarations \\
\midrule
\S\ref{subsec:fock}--\ref{subsec:hamiltonian} & Fock space, CAR, adjoints, occupation and interaction operators & \code{Challenge.lean} (all 51 model declarations); \code{FiniteU/Model.lean} (43 model declarations: \code{Site}, \code{Mode}, \code{Cfg}, \code{Ket}, \code{Op}, \code{rank}, \code{index}, \code{A}, \code{B}, \code{D}, \code{bit}, \code{create}, \code{destroy}, \code{T}, \code{Valid}, \code{cut}, \code{H}, \code{raise}, \code{lower}, \code{sMax}, \code{Sz}, \code{casimir}, \code{Physical}, \code{Weight}, \code{Spin}, \code{pair}, \code{mass}, \code{energy}, \code{E}\(_{0}\), \code{ES}, \code{EF}, \code{w}, \code{X}, etc.); \code{FiniteU/Numbers.lean} (3 model declarations: \code{n}, \code{number}, \code{interaction}); \code{FiniteU/CAR.lean}, \code{FiniteU/Forms.lean}, \code{FiniteU/Adjoint.lean} \\
\S\ref{subsec:staggered} & Staggered hopping-sign equivalence & \code{FiniteU/Gauge.lean} (4 model declarations: \code{color}, \code{shade}, \code{gauge}, \code{Hminus}; plus \code{gauge_spin}, \code{gauge_H}) \\
\S\ref{subsec:spin-sectors} & Spin symmetry, attainment, highest weights, disjoint singlets & \code{FiniteU/Bilinear.lean}, \code{FiniteU/Symmetry.lean}, \code{FiniteU/Highest.lean} (1 model declaration: \code{block}; plus \code{climb}, \code{top_rep}), \code{FiniteU/Variational.lean} (\code{minimizer}, \code{ground_exists}, \code{sector_exists}), \code{FiniteU/Singlets.lean}, \code{FiniteU/Sectors.lean} (\code{allowed_spin}) \\
\S\ref{sec:projected} & Projected isometry, string parity, polarized and dilute transfers & \code{FiniteU/Projected.lean} (\code{pack}, \code{orient}, \code{pull}), \code{FiniteU/Isometry.lean}, \code{FiniteU/Strings.lean} (\code{lead}, \code{lead_cross}, \code{coeff_hole_up}, \code{coeff_hole_down}), \code{FiniteU/Intertwine.lean} (\code{pull_H}, \code{pull_energy}), \code{FiniteU/Electronic.lean} (\code{electronic_map}), \code{FiniteU/Polarized.lean} (\code{saturated_value}, \code{spiral_trial}, \code{projected_dilute}); 50 verbatim \code{Nagaoka/*.lean} modules \\
\S\ref{sec:lower} & Reciprocal-weight edge weighting and finite-\(u\) lower bounds & \code{FiniteU/Moves.lean}, \code{FiniteU/Degree.lean} (\code{keep}, \code{rate}, \code{charge}, \code{row}, \code{local_degree}, \code{row_le}), \code{FiniteU/Schur.lean} (\code{young}, \code{edge_pair}, \code{kinetic_compare}), \code{FiniteU/Lower.lean} (\code{scale}, \code{row_scalar}, \code{finite_lower}, \code{finite_coarse}, \code{finite_dilute}), \code{FiniteU/Envelope.lean} (\code{ground_lower}, \code{sector_lower}) \\
\S\ref{sec:trial} & Two-strip and vertical-dimer trial state and finite-\(u\) bound & \code{FiniteU/Geometry.lean} (\code{Trial.width}, \code{Trial.strip}, \code{Trial.tag}, \code{Trial.fixed}, \code{Trial.mateStep}), \code{FiniteU/Labels.lean} (\code{Trial.dimer_count}), \code{FiniteU/Support.lean} (\code{Trial.Support}, \code{Trial.Support.coeff}), \code{FiniteU/Orbitals.lean} (\code{Trial.band_wave}, \code{Trial.dimer_wave}), \code{FiniteU/Product.lean} (\code{Trial.}\(\psi\), \code{Trial.T_action}), \code{FiniteU/TrialEnergy.lean} (\code{Trial.restricted_eigen}, \code{Trial.root}, \code{Trial.strip_bound}, \code{Trial.dimer_trial}) \\
\S\ref{sec:assembly} & Convex combination and uniform spin-drop assembly & \code{FiniteU/Gap.lean} (\code{two_scales}, \code{margin}, \code{gap_sector}, \code{gap_spin}, \code{gap_weight}, \code{gap_polar}, \code{sector_drop}, \code{vector_drop}), \code{Solution.lean} \\
\bottomrule
\end{tabularx}
\end{table}

\clearpage
\subsection{Archived verification record and scope}\label{subsec:verif-record}

As documented in \code{docs/Verification.md} of \code{nagaoka-finite-u-lean}, a single clean Linux x86-64 verification pass (\code{VERIFY_JOBS=4 scripts/verify.sh} on 2026-12-26 UTC, total wall time 150.57~s, peak single-job RSS 4.36~GiB, peak half-second sampled sum of concurrent worker RSS 8.98~GiB) executed all checks in two parallel stages (covering 99 verification inputs and 416,596 bytes prior to standalone documentation and workflow packaging) and matched all seven normalized deterministic outputs against \code{scripts/expected/*.out} byte-for-byte:
\begin{enumerate}
  \item \emph{Clean build and axiom audit.} All 81 solution modules (\code{Solution.lean}, 30 \code{FiniteU/} modules, and 50 \code{Nagaoka/} modules) compiled from an empty \code{.lake/build} in 101.12~s with zero warnings; only the independent \code{Challenge.lean} emitted the eleven expected \code{sorry} warnings. Running \code{Axioms.lean} confirmed that every target depends exclusively on \code{[propext, Classical.choice, Quot.sound]}.
  \item \emph{Full declaration and model-definition audit.} \code{scripts/Interface.lean} loaded \code{Challenge} and \code{Solution} into separate environments forked from the same Mathlib input, audited all 1,760 local kernel declarations in \code{Solution} (1,476 theorems and 272 definitions, plus generated auxiliaries and private declarations) and all 59 declarations in the \code{Challenge} model, and verified body-for-body and type-for-type equality of all 51 named model definitions via \code{Lake.Check.compareAt}.
  \item \emph{Sandboxed dual-kernel comparison.} \code{scripts/compare.sh} invoked \code{lake comparator} inside a Linux \code{bubblewrap} sandbox (48.78~s total), exporting the exact public signatures on both sides. Both Lean's default kernel and the independent external checker \code{con-ron} (\code{v4.37.0-rc2}, \code{--jobs=2 --verified}, 30,065 exported declarations) accepted the solution.
  \item \emph{Independent exact integer occupation checks.} Outside Lean, \code{scripts/electrons.py} checked all 9,080 configurations and 129,920 directed hops at \(L = 4, N_e = 14, m \in \{0, 1\}\) against the standard electron wedge basis (verifying every CAR sign, staggered sign, and row-degree bound: 11,648 decreasing, 106,624 preserving, and 11,648 increasing \(D\)) and evaluated the full nearest-neighbor electron matrix on the 65,536-configuration scaled integer trial state at \(L = 8, N_e = 62, u = 3/2\) (squared norm \(100{,}000{,}000\), exact support eigenvalue \(-10\)).
\end{enumerate}

The SHA-256 fingerprint of the sorted 84 Lean source files (byte-identical between the 2026-12-26 UTC Linux verification build and standalone revision \code{5e0c43e}) is
\[
  \text{\small\code{66a9152c60f69a1bd09f3758eb0f3cb4e54c427e4427b8f9ba331fa4581761c5}}.
\]
Subsequent standalone packaging updated only documentation, metadata (\code{formalization.yaml}, \code{CITATION.cff}), the GitHub Actions preflight workflow, and \path{scripts/expected/inputs.out}, without re-running Lean or altering any Lean file, \code{comparator.json}, \code{LICENSE}, toolchain pin, manifest, or verification script. In revision \code{5e0c43e}, the SHA-256 digest of \path{scripts/expected/inputs.out} across all 100 verification inputs is
\[
  \text{\small\code{92f8631c5877fcbd3cff9f772731f6dba83016cd503cc19543a0aaea2479c90f}}.
\]

\par\medskip\noindent\emph{Scope of verification.}\enspace
The record above reflects local self-assessment on x86-64 Linux rather than hosted registry execution or independent peer review. While the eleven formal theorems in \code{Challenge.lean} / \code{Solution.lean} are machine-checked by Lean and \code{con-ron}, the prose exposition in Sections~\ref{sec:intro}--\ref{sec:discussion} has no separate machine certification independent of the Lean proof terms.

\end{document}